\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm,top=20mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\AtBeginDocument{}
\usepackage{booktabs,tabularx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdflinkmargin=0.25pt}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint~#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\PRE}[1]{\ensuremath{\mathsf{PRE}_{#1}}}
\title{NIZK-Free, CRS-Free Unbounded-Hop Tight Proxy Re-Encryption with Coherent Quantum Decryption and Proxy Access from Plain LWE}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-02; expanded 2027-01-03}
\makeatletter
\hypersetup{pdftitle={\@title},pdfauthor={Qian Peng, Peiwei Wu},pdfsubject={Proxy re-encryption with registered coherent access}}
\renewcommand{\@maketitle}{
  \begin{center}
    \parbox{.735\linewidth}{\centering\LARGE\@title\par}\par
    \vspace{1em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vspace{.55em}
    {\large\@date\par}
  \end{center}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
In multi-hop proxy re-encryption an honest walk may revisit a vertex
arbitrarily often. Our proxy truncates the public path on a return and
reads each new share from the original root. Every finite honest walk
then decrypts correctly on every tape, without accumulating noise. Our
unidirectional scheme assumes a fixed authenticated directory of independently
generated honest keys and erasure of generation tapes. Owner-local algebraic
checks replace general circuit proofs. We use no external general-NP NIZK,
global CRS, random oracle or quantum random oracle.
From decisional Plain LWE we prove adaptive multi-challenge PRE-CCA2 and
PRE-qCCA2. Challenges are classical. Quantum access covers both decryption
and coherent proxy calls on classically registered batches. Registration
fixes the capability before the call, so the proxy need not log a queried
path. Relative to each challenge, descendant exclusion holds tape-wise for
all post-issuance handles and all non-colliding pre-issuance handles.
An earlier registration can match a later fresh challenge root with
probability at most $2^{-8h}$ per pair. In this case exclusion is statistical
in the reference experiment, not exact on every real tape. The existing
$4096 S^6\epsilon$ budget absorbs the discrepancy, giving a
single-execution advantage loss of $K=16$ with zero final additive error.
Ciphertext size depends on the directory, not the walk length.
\end{abstract}

\begin{table}[!ht]
\caption{Hop limits and oracle access across games. HRA: honest re-encryption attack.}
\label{tab:overview}
\footnotesize
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\linewidth}{@{}l l Y@{}}
\toprule
Work & Setting & Point of comparison \\
\midrule
Canetti--Hohenberger~\cite{ch} & Bidirectional & Multi-hop CCA; exclusion of derivatives \\
Fuchsbauer et al.~\cite{fkkp} & Unidirectional & Adaptive PRE; graph-dependent loss \\
Cohen~\cite{cohen} & PRE definitions & HRA; why CPA alone can be insufficient \\
Cohen et al.~\cite{cohenh} & Ring-LWE & Tight homomorphic HRA, with noise flooding \\
D\"ottling--Nishimaki~\cite{dn} & Universal PRE & Obfuscation and garbled-circuit approaches \\
Davidson et al.~\cite{ddlm} & Key compromise & Strong post-compromise security \\
Lai et al.~\cite{lai} & Unidirectional & Constant-size multi-hop CCA via obfuscation \\
Kamath et al.~\cite{kkpw} & Reduction bounds & Key-committing reductions from two PKE properties \\
Zhao--Wang--Weng~\cite{zww} & Lattice PRE & Unbounded-hop homomorphic CPA with circular security \\
Zhao et al.~\cite{zhao} & Attribute-based & Homomorphic PRE extension with unbounded hops \\
Ling et al.~\cite{ling} & Pairings & Tight single-hop adaptive multi-challenge HRA \\
Wan et al.~\cite{wan} & Lattices & Adaptive HRA with unbounded hops \\
Qian--Chen--Han~\cite{qch} & MDDH, bidirectional & \PRE{1}, \PRE{2}: tight single- and multi-challenge HRA \\
\quad \emph{CCA variants}~\cite{qch} & MDDH with NIZK & \PRE{3}: tight single; \PRE{4}: $O(\log\lambda)$ multi-challenge \\
Jo--Sato--Shikata~\cite{jo} & Group actions & Single-hop CCA2 in the (quantum) random oracle model \\
Yin--Zhang~\cite{yz} & Nested PRE & Single-hop restricted CCA2 under key exposure \\
\midrule
Peikert--Shiehian~\cite{ps} & Plain LWE & General noninteractive zero knowledge for NP \\
Han et al.~\cite{hlwg} & Multi-user LWE & Almost-tight PKE and signatures under corruption \\
Alamati--Maram~\cite{am} & Quantum CCA & PKE from concrete assumptions, including LWE \\
Boneh--Zhandry~\cite{bz} & Quantum queries & Superposition decryption with classical challenges \\
Chevalier et al.~\cite{cev} & Quantum notions & Classical versus quantum challenge interfaces \\
Benedikt et al.~\cite{bgs} & Type-2 oracles & Alternative quantum encryption and decryption access \\
\midrule
Peng--Wu v1.0.0~\cite{v100} & Plain LWE, CRS & $K=64$; coherent decryption, classical proxy \\
\textbf{This work} & Plain LWE, directed & $K=16$; coherent decryption and registered proxy access \\
\bottomrule
\end{tabularx}
\end{table}
\clearpage

\section{Introduction and main result}\label{sec:1}

Suppose a ciphertext goes from Alice through Bob to Carol, then back
to Bob. The proxy can simply drop the step to Carol. On a new edge out
of Bob it reads and certifies a share from Alice's original ciphertext
with a persistent re-key. Neither a return nor a new hop passes residual
noise from one delegation to the next. The sender pays
for this freedom by preparing a share for every vertex and directed edge.

Now suppose the ciphertext is a challenge. A return to Bob needs no
new entry in the challenge record, whereas a successful hidden extension
does. Logging which operation a coherent caller chose would distinguish
the branches. We register the possible extensions classically, before the
call. The exclusion rule then depends on when the proxy acquired that
capability.

\begin{theorem}[Adaptive security under registration-time capability semantics]
\label{thm:main}
Fix $n\ge 2$, polynomial directory size $N\ge 1$ and message length
$\ell\ge 1$. With honest independent key generation, an authenticated
directory and erasure of generation tapes, the scheme of
Section~\ref{sec:7} has perfect correctness for every finite directed walk.
For the full authentication depth $d_T=h$, let $p_b$ be the probability
of output one under common challenge bit $b$ for any polynomial-time
adversary in Section~\ref{sec:2}, optionally with the registered interface
of Section~\ref{sec:11}. There are two single-execution decision tests
for the Plain LWE distribution of Section~\ref{sec:3} satisfying
\begin{equation}\label{eq:1}
 |p_0-p_1|\le 16\max_{\pm}\operatorname{Adv}_{\rm DLWE}(R_\pm).
\end{equation}
This yields adaptive multi-challenge PRE-CCA2 under classical hardness
and PRE-qCCA2 under quantum hardness. Challenges, corruptions, re-key
disclosures, ordinary proxy requests and batch registration are classical.
Decryption and access to the registered proxy functions may be coherent
before and after challenges.

Relative to each challenge, descendant exclusion holds tape-wise for
every handle registered after issuance and every non-colliding handle
registered before issuance. A pre-issuance handle colliding with a later
fresh challenge root need not satisfy exact exclusion. This event has
probability at most $2^{-8h}$ per registration-root/challenge pair.
Sections~\ref{sec:8.2} and~\ref{sec:11} treat it statistically in the
reference experiment, within the existing $4096 S^6\epsilon$ budget of
Section~\ref{sec:10}. The loss is $K=16$ with zero final additive error.
\end{theorem}

\paragraph{Lengths and clocks.}
The polynomial-time conclusion of Theorem~\ref{thm:main} requires
$N=N(n)$ and $\ell=\ell(n)$ polynomially bounded in $n$. We fix a polynomial
adversary clock and a polynomial bound $Q=Q(n)$ on the expanded schedule,
including registration, its pairs, signing opportunities, snapshot entries
and coherent uses (Section~\ref{sec:11.3}). All input and output widths,
the reduction's running time and its padded sample count $4T_0$ are then
polynomial in $n$. Here $S$ in Section~\ref{sec:10} is a numerical budget,
not the party set of Section~\ref{sec:2}. The finite inequalities count
the numerical length $\ell$, not the length of its binary representation.

Advantage here is the absolute difference between acceptance probabilities.
One batch under one secret suffices for each test. It invokes the
adversary at most once and needs neither rewinding, inversion nor sign
estimation. It guesses no user, edge, hop or challenge position. The loss
bound concerns advantage, not running time, and allows nonzero intermediate
statistical distances. Only the reduction needs the adversary's clock.
The short-depth variant
$d_T=k^2$ satisfies~\eqref{eq:1} eventually for every fixed polynomial
clock, with the precise finite condition in Section~\ref{sec:10}.

\paragraph{What remains public.}
Each owner generates its own public verification matrices. In place of
an external general-purpose NIZK for NP we give local noninteractive
algebraic arguments, simultaneously sound in the real mode and witness
indistinguishable in a comparison mode. There is no global CRS, ROM or
QROM. We still need proof data and honest verification keys. Anyone can
shorten the public route: directionality governs the issuance of re-keys,
not the irrevocability of a hop. We claim neither route privacy nor
security for quantum challenges.

\subsection{Changes from the archived preprint}\label{sec:history}
Our preprint~\cite{v100} first appeared on 2027-01-02. The DOI for
v1.0.0 is \doi{10.5281/zenodo.25910063}; the series DOI is
\doi{10.5281/zenodo.25910062}. Its Theorem~1 gives $K=64$ for coherent
decryption and classical proxy requests. Theorem~\ref{thm:main} cuts the
loss fourfold, $64/16=4$, and
adds registered-batch coherent proxy access. We compare advantage losses,
not running times or identical interfaces.

The earlier Boolean compiler and shared proof parameters were part of
the construction~\cite[Sections~4.3 and
5.2]{v100}, not an external service. Direct checks on projection columns
and linear sums remove that layer and the global CRS without importing a
general-NP NIZK. We retain the path game, naming by table owner, coupled
relabeling, bounded-error controls and finite statistical accounting.

Up to logarithms, the directory uses $O(N^4n^2+Nn^3)$ bits. Full and
short-depth ciphertexts use $O(N^4n^4+Nn^5+n\ell)$ and
$O(N^4n^4+n\ell)$ bits, respectively. A directory-independent cubic
ciphertext bound remains open. Sections~\ref{sec:12} and~\ref{sec:13}
distinguish the actual costs from lower bounds for particular layouts.

\subsection{Related work and the comparison games}\label{sec:prior}
\paragraph{Paths, exposure and attacks.}
Canetti--Hohenberger~\cite{ch} exclude derivatives in bidirectional
multi-hop CCA security. Here an exclusion depends on exact root bytes,
original payloads and a record-specific history of hidden steps.
Fuchsbauer--Kamath--Klein--Pietrzak (FKKP)~\cite{fkkp} obtain adaptive
unidirectional PRE with graph-dependent loss, quasi-polynomial on
chains and trees. Cohen~\cite{cohen} shows why CPA alone can be inadequate
and introduces HRA. HRA lets the adversary see honest transformations;
it does not provide our decryption interface. Davidson--Deo--Lee--Martin
study strong post-compromise security~\cite{ddlm}, a different exposure
goal. Repeated requests here return the same complete edge secret, not
ephemeral re-keys; see Yin~\cite{yin} for this distinction.

\paragraph{\texorpdfstring{F\kern.06em unctionality}{Functionality} and size.}
D\"ottling--Nishimaki~\cite{dn} study universal PRE via probabilistic
obfuscation and relaxed alternatives using garbled circuits.
Lai--Huang--Au--Mao~\cite{lai} achieve constant-size unidirectional
multi-hop CCA using indistinguishability obfuscation. We do not match
that compactness. Cohen et al.~\cite{cohenh} give tight concrete
homomorphic HRA security with ring-LWE and noise flooding; full
homomorphism requires bootstrapping in that construction.
Zhao--Wang--Weng~\cite[Theorem~4]{zww} give constant-size unbounded-hop
fully homomorphic PRE with selective-target CPA security under circular security, DLWE
and RLWE. Zhao et al.~\cite{zhao} extend unbounded-depth homomorphic
attribute-based encryption to unbounded-hop attribute-based PRE.
Wan et al.~\cite{wan} use FHEW-like techniques for unbounded-hop adaptive
HRA. We neither require circular security nor claim homomorphism.

\paragraph{Tightness and directionality.}
Ling et al.~\cite{ling} obtain constant-loss adaptive multi-challenge
security in composite-order bilinear groups, classified as single-hop
unidirectional HRA in Qian--Chen--Han~\cite[Table~1, p.~4]{qch}.
We follow the numbering in the full ePrint paper's table, not its
landing-page abstract. It reports four adaptive \emph{bidirectional} multi-hop MDDH
schemes: \PRE{1} and \PRE{2} are tight for single- and multi-challenge
HRA; \PRE{3} is tight for single-challenge CCA; \PRE{4} is almost tight
for multi-challenge CCA with $O(\log\lambda)$ loss. The CCA variants use
language-malleable special simulation-sound NIZKs. Our comparison is
specifically with unidirectional, authenticated-directory PRE under
Plain LWE, constant multi-challenge loss, no external NIZK and coherent
access under the registration rule. We make no general priority claim
for tight adaptive multi-hop CCA.

\paragraph{Why the graph lower bounds are compatible.}
Kamath--Klein--Pietrzak--Walter (KKPW)~\cite[Section~9, Lemma~9 and
Corollaries~12--14]{kkpw} couple key-committing straight-line reductions
to a graph game when adaptive PRE-CPA is reduced to IND-CPA of an
underlying encryption scheme and weak key privacy. Corollaries~12 and~13
address oblivious key-committing reductions on paths and rooted binary
in-trees with 1- and 2-weak key privacy, respectively. Corollary~14 gives
exponential loss even without obliviousness for unrestricted adaptive
PRE-CPA in the stated straight-line class with $N$-weak key privacy.
Our tests do not call an IND-CPA or weak-key-privacy challenger. They
consume decision-LWE rows directly, translate labels jointly across
origins and embed affine offsets in both public openings and private
deliveries (Section~\ref{sec:9.2}). This is not the reduction interface
of the coupling lemma. Avoiding guesses alone would not distinguish the
two settings, and~\eqref{eq:1} does not contradict those bounds.

\paragraph{Proofs and quantum interfaces.}
Peikert--Shiehian~\cite{ps} construct NIZKs for general NP from plain
LWE. Our contribution here is the specialized check, not a new general
NP result. Han--Liu--Wang--Gu~\cite{hlwg} obtain almost-tight adaptive
multi-user LWE encryption and signatures. Adding users, signatures or
ciphertexts does not increase their loss, which is quadratic in the
security parameter.
Jo--Sato--Shikata~\cite{jo} give unidirectional single-hop CCA2 from
group actions in the ROM and QROM. Yin--Zhang~\cite{yz} give single-hop
restricted CCA2: for an honest delegator, exposure of an outgoing key
precludes also obtaining re-encryptions to corrupt recipients.
Neither comparison supplies a coherent
registered proxy in our model.

Boneh--Zhandry~\cite{bz} study superposition decryption, and
Alamati--Maram~\cite{am} give quantum CCA-secure public-key encryption
including LWE constructions. As in the distinction of
Chevalier--Ebrahimi--Vu~\cite{cev}, our challenges are classical, not
fully quantum. We use clean XOR calls, not the type-2 access of
Benedikt--Gagliardoni--Struck~\cite{bgs}. Table~\ref{tab:overview}
separates these issues from the number of permitted hops.

\subsection{What a later re-key must reveal}\label{sec:guide}
Bob can discard the step to Carol, but the adversary can keep a copy.
A later disclosure of that edge key must explain the share in the copy
and every other use of the edge, even on roots with different origins.
Each private location has up to eight slots. The owner retains a key for
only one. On a primary root all slots agree. For challenges we switch
to an exceptional signing path so that the other slots can carry
alternative records. Three constraints govern the order of the proof.
\begin{enumerate}
\item The original public opening is unique except on a bounded event.
We fix the rule for released edges while uniqueness still justifies it,
before giving the alternatives valid openings of their own.
\item A recipient reads private tables along reversed prefixes, starting
with the first edge and ending with its own vertex share. Reversing the
graph gives all origins a common source. Once we replace the private
oracle answers, we can relabel every occurrence of a name together
across origins without changing the view.
\item We must never select a tuple with marked output but no marked
input. Yet it must appear in the ciphertext. Affine offsets in the
opening and delivery equations let us transmit such a tuple without
knowing the missing bits.
\end{enumerate}

\section{Syntax and experiment}\label{sec:2}

There are \(N\ge1\) honest owners, polynomial in the security parameter, and fixed
message length \(\ell\ge1\). Write \([N]=\{0,\ldots,N-1\}\), \(c=N+N^2\), and let
\(\mathcal P\) denote the following set of \(c\) parties. Parties are \(V_i\) and
\(E_{ij}\) including loops. User \(i\) holds the vertex key and every outgoing
edge key. \textsc{ReKeyGen} returns the indicated whole edge key,
unidirectionally, without recipient help. Corruption gives all retained secret
state. Discarded generation tapes and ephemeral sender randomness are outside that
state.

Root equality is a test on bytes. We therefore use injective typed
encodings of fixed width, with checked lengths and ranges, zero unused
fields and a distinct failure code. Widths are maxima over directory
indices and origins; shorter encodings are padded. Vertices run from 0 to
\(N-1\). A root~\(R\) specifies an origin~\(r\). A ciphertext at \(i\) pairs
this root with a simple directed path from \(r\) to \(i\), padded to
\(N-1\) steps. Each step carries a destination, an edge payload and a
certificate on \emph{exactly} the root, edge and payload. Validation checks
syntax, incidences, simplicity, endpoint, signatures, algebraic conditions
and openings. Steps on one root may be spliced subject to validation.
A visit to a vertex on the path truncates there, so a loop changes nothing.
A proper extension appends one step.

\paragraph{Canonical fields.}
Tuple fields appear in the stated order. An integer in $[a,b]$ has offset
from $a$ encoded in $\lceil\log_2(b-a+1)\rceil$ bits, least significant
first. Unused codes are invalid. Residues occupy $w$ bits, including a
packet's index residue. Indices increase, tuples of indices are ordered
lexicographically, vertices precede edges, and packets within a party
follow Section~\ref{sec:4.1}. Physical slots and candidates start at zero.
Matrices run down successive columns, vectors in coordinate order and
powers from zero upwards. A ciphertext gives the root, step count and
steps in traversal order. Each step gives destination, payload and
certificate; the prefix determines the source. An oracle result starts
with one for success or zero for failure, with an all-zero failure payload.
Right padding fills unused positions with zeros; any nonzero fill is
invalid. Consecutive bits fill bytes starting at bit zero. Only the outer
byte string is padded to a multiple of eight. Embedded fields retain their
prescribed bit widths regardless of host representation.

The game tracks corruptions \(C\), released edges \(E\) and one record per
accepted challenge \(a\): its exact root, origin, original edge payloads and
list of exact steps issued by extending its derivatives. With \(J_a\) the
listed edges and \(D=E\cup(C\times[N])\), the prospective test is
\begin{equation}\label{eq:2}
  \operatorname{Reach}_{D\cup J_a}(r_a)\cap C=\varnothing
        \quad\text{for every }a.
\end{equation}
Reach includes the start. A derivative for a record must validate at the
exact root. Each step must carry its original payload and either use a
released edge in \(D\) with any verifying certificate or appear exactly on
record \(a\)'s list. The empty path qualifies. Repeated roots keep separate
records. One record covering the entire path suffices to deny decryption.
For an ordinary proxy request, a record matches only if the root bytes
agree and the supplied path is a derivative in that record. Registration
in Section~\ref{sec:11} instead asks whether an eligible path exists in
that record. Neither test pools histories. A denial changes nothing.

\begin{enumerate}
\item \textsc{Challenge} takes an origin and two messages of the prescribed
length. If~\eqref{eq:2} holds with a new empty list, it issues a fresh
encryption of the side selected by the experiment's common bit.
\item \textsc{Corrupt} and \textsc{ReKey} test~\eqref{eq:2} and return the
indicated secrets consistently. Their updates are permanent.
\item \textsc{Proxy} validates at the supplied source. Truncation is public.
For a proper extension of a derivative, it tests~\eqref{eq:2} with the edge
added to every matching record and lists the actual step in each on success.
Other inputs undergo ordinary re-encryption without a ledger update.
Failures yield no certificate.
\item \textsc{Decrypt} denies derivatives, otherwise returns ordinary decryption.
It can be queried before and after challenges as XOR of a fixed-width encoding
into a target at any address, including malformed strings. Controls are allowed.
There is no measurement, history update or exposed work bit. All other interfaces
so far have one classical history. Local operations by the attacker are
unrestricted.
\end{enumerate}

\paragraph{One increasing set for all origins.}
Key allocation alone needs a common view of the graph. The party set
\(S\) consists of corrupt vertices and the edges in \(D\cup\bigcup_a J_a\),
across \emph{all} origins. Let \(R(S)\) contain exactly the vertices that
can reach a vertex party of \(S\) along its edge parties. It grows monotonically, yet
\[
                            r_a\notin R(S)\quad\text{for every record }a.
\]
To see why, consider the union of the records' forward reachable sets.
It contains every issued origin, avoids corrupt vertices and is closed
under \(D\). Every listed edge had a reachable tail in its own record
when issued, so its head already belongs to the union. This proves closure
under the listed edges as well. Once an origin enters \(R(S)\), it cannot
have had a challenge, nor can it receive one: the same argument would
apply after the proposed admission. Exclusion still uses individual records.

\section{Parameters, projections and distributions}\label{sec:3}

Each table must deliver an exact value to the next. We first give the
decoding margin, then distinguish the distribution changes available at
uniform and genuine keys. For \(n\ge2\) put
\[
 k=\lceil\log_2(2n)\rceil,\quad w=64k,\quad q=2^w<(4n)^{64},
 \quad h=nw,\quad m=(n+1)w,\quad L=32m,\quad t=n^2.
\]
Arithmetic is over \(\mathbb Z_q\), low bits first, with errors from
\(\chi=\mathrm{Bin}(2t,1/2)-t\). Each classical sample \((a,b)\) has a fresh
uniform \(a\in\mathbb Z_q^n\). In the genuine law \(b=a^Ts+e\) with one shared
uniform secret and independent errors; in the other law responses are
independent uniform. We assume decision hardness for the respective
classical or quantum machines at the polynomial sample counts below.
No worst-case or error conversion is used.
Write \(\epsilon=2^{-3h}\). Here \(k\le n,\ h\ge256,\ h\le64n^2\le(2n)^4,\ q\ge
h^{16}\).

A projection key \(K=(A,y)\) has \(L\) genuine rows with secret \(v\). For a
vector of integers \(u\) and residue \(x\) define
\[
     P_K(u,x)=(A^Tu,y^Tu+x).
\]
Its residual against \((-v,1)\) is \(x+e_K^T u\). Ordinary delivery of one residue
\(x\) has \(w\) columns
\begin{equation}\label{eq:3}
  P_K(r_j,2^j x+\eta_j),\qquad 0\le j<w,
\end{equation}
with fresh independent binary length-\(L\) seeds and \(\eta_j\sim\chi\).
Even a short index uses all columns. The decoder rounds the highest power
to the nearer of 0 and \(q/2\), breaking ties toward zero, then subtracts
known low bits at each successively lower power before rounding again.
It recovers exactly whenever all residual errors have circular magnitude
below \(q/4\): the unknown higher bits vanish and the current bit
gives one of the two centers. Allowing \(|\eta_j|\le 2t\) gives \((L+2)t<q/4\). A
vector uses componentwise delivery. A binary label at a location with more than
two choices is implemented by a tuple of binary coordinates.

\subsection{\texorpdfstring{T\kern.06em wo}{Two} elementary distance bounds}\label{sec:3.1}

For a uniform matrix mapping binary strings to \(b_0\) bits of residues, distinct
inputs collide with probability \(2^{-b_0}\) because a difference has a unit
entry. The same bound works for any family with that collision probability. With
matrix-independent input and side information \((U,Z)\), average distance of its
image from fresh uniform given matrix and side data is at most
\begin{equation}\label{eq:4}
  \tfrac12\sqrt{2^{b_0}\,\mathbb E_Z\sum_u\Pr(U=u\mid Z)^2}.
\end{equation}
Expanding the squared distance from the flat vector in terms of collisions
and applying Cauchy--Schwarz and Jensen gives the bound. For independent fair bits with
side data of support size \(B\), the collision term is at most \(B2^{-|U|}\) for
deterministic side data. Translations, even as functions of the matrix, preserve
the fixed-matrix distance. A wide power-of-two box has independent low bits given
higher bits.

On uniform \(K\),~\eqref{eq:3} can be made independent uniform at expected cost at
most \(2^{(m-L)/2}/2\le\epsilon\) per column. On a genuine key the following
\emph{different} replacement is possible. Write \(e_K=y-Av\). Conditional on this
error vector the integer \(e_K^T r\) has at most \(2Lt+1\) values. By~\eqref{eq:4}
the top \(A^Tr\) can be made uniform independent of this residual at average cost
at most
\[
       \delta=\tfrac12\sqrt{2^h(2Lt+1)2^{-L}} .
\]
Consequently one can \emph{add} to \(P_K(r,2^j x)\) an independent fresh column
\((a,a^Tv+\eta)\) in place of \((0,\eta)\), at cost at most
\(2\delta\le\epsilon\). With an independent flat top, the two laws agree exactly
in top and residual. The seed is never opened in applications of this replacement.
Keeping the original \(\eta\) as well would change the noise law. For adaptive
translations chosen before the fresh seed, we sum these fixed-key bounds
over potential keys and uses and only then average.

\subsection{Many blocks with one decision secret}\label{sec:3.2}

A fresh uniform shift \(u\) for each block changes each response to
\(b+a^Tu\). Conditional on \(s\), the represented secrets \(u+s\) are
independent uniform, and uniform responses stay uniform. More generally,
a fresh response with additional offset \(d+g^Ts\) comes from the pair
\begin{equation}\label{eq:5}
  a=A_*-g,\qquad b_*+a^Tu+d
\end{equation}
on a fresh input row \((A_*,b_*)\). The top is again fresh uniform. This permits
an unknown vector to be sent in~\eqref{eq:3} using Section~\ref{sec:3.1}. The
shift is retained for all uses of the same key. Equation~\eqref{eq:5} denotes a
fresh row under \(v=u+s\) because
\[
 b_*+a^Tu+d=(a+g)^Ts+e+a^Tu+d=a^T v+d+g^Ts+e.
\]
Every disclosure that needs a secret uses a locally known key. All matrices,
shifts and secrets in the scheme have independent tapes except for the stated
shared names or relations.

\section{The graph and the packet format}\label{sec:4}

Write \(G=I_n\otimes(1,2,\ldots,2^{w-1})\). A packet takes one or two named input
vectors \(z_i\) and sends one vector \(z_o\) using a row for each column \(g\) of
\(G\),
\begin{equation}\label{eq:6}
  ((a_i)_i,y),\qquad y=\sum_i a_i^Tz_i+g^Tz_o+e .
\end{equation}
Coefficients are fresh uniform, errors are independent draws from \(\chi\),
and vectors are independently uniform by \emph{name}. Once the recipient
subtracts the known inputs, the power decoder recovers the next key exactly.
A bit packet substitutes \((q/2)\mu\) for the output product. Thus the next
packet takes a key as input, not the preceding packet's noisy response.

\subsection{One table per party, read on the reversed prefix}\label{sec:4.1}

For evaluation only, the graph has a new source \(*\) and reversed edges.
Party \(V_i\) is the arc \(*\to i\) and \(E_{ij}\) the arc \(j\to i\). Write \(a(p)\)
and \(b(p)\) for the tail and head in this orientation. Now \(R(S)\) is exactly
the set of ordinary vertices reached from \(*\). A ciphertext path
\(r=v_0,\ldots,v_s\) gives the reversed witness
\[
          *\xrightarrow{V_{v_s}}v_s\xrightarrow{e_s}v_{s-1}
          \cdots\xrightarrow{e_1}v_0=r,
          \qquad e_j=E_{v_{j-1},v_j}.
\]

The public table \(U_0\) uses an independent input \(k_p^0\) per party and vertex
wires \(z_i^0\). It has one packet \(k^0_{V_i}\to z_i^0\) per vertex, one
\((z_j^0,k^0_{E_{ij}})\to z_i^0\) per nonloop, and one row per message bit under
\(z_r^0\). The \(N^2\) internal packets have fresh coins. Directed cycles are
allowed in the equations. Evaluation follows just the indicated reversed path. The
affine proof below uses no postulate of security under cyclic key encryption.

Every party \(d\), including each vertex, has a private table starting at \(b(d)\)
with fresh local vertex wires \(z_{d,i}\), a final wire \(f_d\) and independent
inputs \(k_{d,p}\) for edge parties \(p\). Its share is the following flat list.

\begin{enumerate}
\item The start \(z_{d,b(d)}\) is clear \emph{within this share}.
\item Every nonloop has a packet \((z_{d,j},k_{d,E_{ij}})\to z_{d,i}\).
\item The terminal packet \(z_{d,r}\to f_d\) uses the actual origin.
\item Under \(f_d\) the output list has individual packets for \(k^0_d\) and,
for an edge owner \(d\), all \((k_{p,d})_{p\in\mathcal P}\). For vertex owners
those \(c\) positions hold independent dummy outputs with distinct private
names. Loop inputs are unused but keep their canonical output positions.
\end{enumerate}

Every share therefore has exactly
\begin{equation}\label{eq:7}
  P=1+N(N-1)+1+(1+c)=2N^2+3
\end{equation}
locations. Only the terminal packet references the choice of origin in the private
layout.

\paragraph{Reconstruction.}
The recipient processes edges in their original order \(e_1,\ldots,e_s\),
then the vertex party \(V_{v_s}\). Why does a backwards traversal work in
this order? Table \(e_j\) starts at \(v_{j-1}\). To follow
\(e_{j-1},\ldots,e_1\) back to \(r\), it needs only inputs already in the
output lists of earlier edges. The first traversal is empty. Each traversal
unlocks the terminal packet and hence the next output list. The vertex
table follows the full reversed edge path. The recovered base inputs now
suffice to read \(U_0\) on the reversed witness. This induction includes
the empty path and \(N=1\). On arbitrary data the decoder follows the
supplied path with deterministic ties. No lookup depends on a later
list, and no table contains a copy of another.

\subsection{Permanent labels from a common cut}\label{sec:4.2}

A mark will be the binary coefficient of the reduction's common unknown
secret in a vector. It is private to the proof. Public vertex wires and
all \(k^0_{V_i}\) have fixed label one; all \(k^0_{E_{ij}}\) have fixed zero.
Thus every public packet, including each message row, has a marked input.
Clear private starts have fixed zero. All remaining private names admit
both labels 0 and 1. A packet has one slot per tuple of input and output
labels, at most eight. A clear start has a single slot. Only the counts matter to honest
encryption. All locations except the terminal packet have one selector and key
array \emph{shared across origins}. Each party has a separate terminal location
for each possible origin, of which only one is used in a root.

When \(d\) first becomes active, we add it to the previously activated
parties and compute \(R=R(S)\), including \(*\) in \(R\) for this calculation.
The same cut serves every origin.

\begin{itemize}
\item If \(b(d)\in R\), then \(f_d\) and the table's vertex wires outside
\(R\) receive one. The inputs \(k_{d,p}\) marked one are precisely those
for reversed edges leaving \(R\). All other input and vertex marks are zero.
\item Otherwise every input and internal wire, including \(f_d\), receives
zero. Dummy outputs always receive zero.
\item The table's own inputs are assigned before its output references.
Existing output marks persist; each unassigned \(k_{p,d}\) on this list
receives zero. Base labels remain as above.
\end{itemize}

A \emph{forbidden tuple} has all inputs zero and output one. At a terminal
location whose origin \(r\) already belongs to \(R\), we choose a local tuple
with output zero independently of the marks. This origin has never had and
will never have a challenge. Only its unused origin-specific terminal
selector admits this exception. All choices persist, even those made for
origins that enter \(R\) later.

\begin{lemma}[Permanent labels]\label{lem:labels}
No mark changes, and on every selected tuple
\[
                  b_o=1\quad\Longrightarrow\quad\sum_i b_i\ge1.
\]
\end{lemma}
\begin{proof}
The only possible conflict is with an earlier assignment. A previously
assigned input of a new table received zero in the output list of an
already present edge. Neither that edge nor a diagonal edge can cross
the current cut. In a table with marked final wire the start is in \(R\).
A marked graph target has a marked source or a crossing
input. For \(r\notin R\) the terminal packet to a marked final wire has a marked
input since its target origin is outside \(R\). The exceptional local choices use
output zero.

For the lists, a marked reference \(k_{p,d}\) was marked at an earlier activation
of \(p\) with \(a(d)\) already reached in the reversed graph. That tail remains
reached. After adding \(d\), its \emph{head} is reached as well, so \(f_d\) is
marked. The only marked base outputs are those of vertex parties, whose heads are
reached immediately upon activation. Reversal fixes the source, leaving
only the terminal packet of each private table to depend on the target.
\end{proof}

\subsection{Sending only an index and the responses}\label{sec:4.3}

A location with \(d\) slots has \(d\) independent public candidate coefficient
arrays, each for the \emph{whole} packet. A private uniform index \(I\in[0,d)\)
selects the array for~\eqref{eq:6}. The record \(x\) contains that index and
the \(h\) response residues, so \(b_x=h+1\). A clear vector has index zero and zero filling
after its \(n\) residues. Public arrays for clear records are empty. The selected
array has the ordinary law independently of the index. These candidate arrays
apply only to private packets. The header has one public copy of its ordinary
rows. No authenticated step has to carry the coefficients.

For an edge location the root additionally has one block per candidate index. At
the chosen index take a uniform \(z\in\mathbb Z_q^n\) and publish
\begin{equation}\label{eq:8}
  (B,Bz+Jx+e),\qquad J=\begin{pmatrix}0_{L\times b_x}\\
                        (I_{b_x}\otimes(1,2,\ldots,2^{w-1}))^T
                        \end{pmatrix}.
\end{equation}
Here \(B\) has independent uniform rows and the errors are independent decision
errors. Both fields of every other block are uniform. For the edge payload
\((x,z)\), verification checks syntax and tests that the residuals lie in
\([-t,t]\) in the block indicated by \(x\). The vertex payload is just \(x\).

Except with probability at most \(\epsilon\) per block the entire honest opening
is unique across the indicated alternatives, charging a union bound over blocks. A
uniform prefix admits any secret with probability at most \(q^n((2t+1)/q)^L\). Two
secrets for a genuine prefix imply that the image of a nonzero difference lies
within \(2t\) of zero in every row. Per row the image is uniform on multiples of a
divisor \(g\le q/2\). For \(g>2t\) only zero passes, otherwise at most
\((4t+g)/q\) passes. Both are at most \(1/2\), so the total is at most
\(q^n2^{-L}\). For one secret the power decoder fixes the whole record. No
uniqueness assumption is used for correctness.

\section{Local authentication with a shifted matrix}\label{sec:5}

A step must authenticate a particular payload on a particular root.
Each owner independently generates the following data for authenticating
roots and steps. For \(r_H=8h, H=r_H h,
s_H=8H\), the owner samples \emph{one} uniform \(n\times(s_H+r_H-1)\) matrix \(M\).
With \(T_j
x\) denoting zero padding with \(j\) leading zeros, \(0\le j<r_H\), the map
\[
         F x=(M T_j x)_{j=0}^{r_H-1}
\]
has \(H\) output bits and acts on short integer inputs by residue arithmetic.
For fixed-length typed strings we iterate it on the preceding \(H\)-bit state,
the next \(H\)-bit block and zero fill, starting at zero. The injective
frame starts with 00 for a verification key, 01 for a root signature
input or 10 for a step signature input. Next comes the bit length, in
the width for zero through the public maximum for that type. The data
are right-padded to that maximum and then to whole $H$-bit blocks.
Signature inputs follow Section~\ref{sec:7} in order, excluding the
signature itself. Within a fixed type and length context, tracing equal
digests backwards on distinct strings gives distinct base inputs of equal image.

For any nonzero short integer difference \(u\), divide out its common power of two
to get \(u'\) having an odd coordinate. The shifted vectors \(T_j u'\) have full
column rank modulo two by the first odd coordinate and triangularity. Thus on
binary inputs collisions have probability \(2^{-H}\) by a unit minor over
\(\mathbb Z_q\), including for just a salt field. For the control test later, the
\emph{undivided} vectors give independent uniform multiples of that power of two
on a uniform response vector. No cancellation of a nonunit in a congruence is
needed.

\subsection{One-time signatures}\label{sec:5.1}

For \(d_s=4h\), the width \(D_s\) is the least power of two not below \(8d_s^2\).
The secret consists of independent \(s_H\times d_s\) arrays \(X_0\) in
\([0,D_s-1]\) and binary \(X_1\). Their columnwise images form the public key
\(V=(FX_0,FX_1)\). A \(d_s\times d_s\) binary array \(D_m\) holds the digest
in its first \(H\) positions down successive columns, with zeros elsewhere.
The signature is
\[
                   S=X_0+X_1D_m
\]
over the integers. Verification checks the corresponding image equation
and the entry range \([0,D_s-1+d_s]\).

Section~\ref{sec:8} needs to distinguish a collision from an exact guess.
Before issuance we compare the first proposed column with its actual
value. After issuance a new message of unchanged digest gives a base
collision. If the digest changes, we compare signatures at the first
changed digest column, using the actual value for the proposed message.
If only the signature changes, we compare at its first changed column.
A difference gives a nonzero collision under \(F\), of maximum norm at
most \(D_s+d_s\). Apart from the exact signed string, only exact guesses
remain.

For a fresh key, even given \(X_1\) and all but the first column of \(X_0\),
guessing that column from its image has probability at most \(2^H D_s^{-s_H}\).
For a used key fix the signed array \(D_m\), a row \(i\) of the digest matrix
where the proposed changed column differs, and reveal every column of \(X_1\)
except column \(i\). The unknown vector is the length-\(s_H\) column of \(X_1\)
indexed by \(i\). For each coordinate \(a\) of that column, subtract the other
contributions from the issued signature row \(a\). This leaves a uniform box
vector plus one fair bit times the fixed binary row of \(D_m\). In the overlap the
bit remains fair. The overlap probability is at least \(1-d_s/D_s\ge3/4\),
independently across \(a\). The expected largest posterior atom of the unknown
column is at most \((5/8)^{s_H}\). The remaining images cost a factor at most
\(2^H\), since \(FX_0\) follows from the signature and \(FX_1\). Knowing the
proposed exact column and the issued column would determine the unknown column by
the nonzero coefficient \(\pm1\). Indeed, for digest matrices \(D_m,D'_m\) and
changed column \(j\), the difference of the two exact signature columns is
\(\sum_u (D'_m-D_m)_{u,j}(X_1)_{:,u}\), with all terms except that at \(i\) known.
Summing over \(i\) accounts for the choice of row.

For adaptively signed messages one must account for \emph{selection by the
images}. For fixed other coins the choice and pre-signing state can depend on the
key only through \(V\). A safe bound unions over the \(2^H\) possible signed
digests in the preceding fixed-digest calculation. For each digest generate the
hypothetical signature, restrict to branches selecting that digest, and use that
the total conditional mass proposing any column value is at most one summed over
proposed values. This reasoning also holds for a basis marginal of a quantum
state. Thus a bound per potential key and call is
\begin{equation}\label{eq:9}
  2^H D_s^{-s_H}+d_s 2^{2H}(5/8)^{s_H}\le 2^{-8h}.
\end{equation}
The last inequality follows from \((5/8)^2<1/2\), \(s_H=8H\) and \(d_s=4h\).
The pre- and post-issuance bounds concern their respective stopped histories.
Until the single signing, the tree and all proof computations see only the public key.

\subsection{Authenticating the exceptional keys}\label{sec:5.2}

Each owner publishes two independent uniform \(H\)-bit values, for root and step
use. Fix depth \(d_T=h\) or the short version \(d_T=k^2\). A path starts at a leaf
with type 00, iterated digest of \(V\), zero field, and a fresh binary salt
filling the remaining \(s_H-2H-2\) positions. Internal inputs have type~01, two
ordered child images and salt. The empty type 10 with two zero fields and salt is
reserved for the analysis. Each node evaluates \(F\). At a nonempty leaf the path
has exactly \(d_T\) internal nodes and ends at the public value. The leaf
and each internal node have distinct salt fields, \(d_T+1\) in all.

For \(Q\le 2^{d_T}\) calls we prepare the first \(Q\) leaves with independent
one-time keys for each owner and type. Their paths and both children of
each internal node on them, with empty nodes for missing subtrees, require
at most \(1+2d_T Q\) nodes. The last independent salt lets us replace a
uniform value by this tree value at cost at most \(\epsilon\) by~\eqref{eq:4},
first conditioning on the matrix and lower data, then averaging.
Separate pools avoid guessing the owner. A duplicate prepared verification
key within a pool stops the comparison with fixed output. The cost per
pair is bounded by the expected largest atom of the first image column
alone, at most \(2^{-H}+2^{(H-s_H)/2}/2\le\epsilon\) by~\eqref{eq:4} on its low bits.

Given a putative path, descend the prepared tree along the given directions. A
first differing node of equal output yields a collision, including expansion of an
empty node. If all match, any different leaf key of the same digest yields a
collision in the iteration. Otherwise Section~\ref{sec:5.1} applies at that
position. This argument requires no extraction assumption on signatures.

\section{Direct checks on columns and linear sums}\label{sec:6}

A sender can prove that several slots deliver the same record without
proving a general circuit computation. The verifier checks the columns
and their linear sums directly. We adapt the prediction method
of~\cite[Section~4.3]{v100}, with \emph{one common challenge vector for a
whole block}. There is no gate table, generic NP relation, truth-table
commitment, Fiat--Shamir transform or external proof system. The private
data in a block are bits \(b_i\) satisfying a fixed system
\begin{equation}\label{eq:10}
  A_0 b=c_0\pmod q,\qquad V_0,J_0\le 8h^4
\end{equation}
with \(V_0\) bits and \(J_0\) equations. Section~\ref{sec:6.4} specifies all rows.
In particular the products to be checked are always by \emph{public} coefficients.
Splitting a long statement into independent blocks keeps the bounds independent of
\(N\).

\subsection{Local key and checks}\label{sec:6.1}

Each owner generates one more genuine projection key \(K\) with secret \(v\) and
matrices
\[
   B_i=U_i+[v]_iG',\quad i=1,\ldots,h,\qquad
   G'=I_{n+1}\otimes(1,2,\ldots,2^{w-1}).
\]
Here \([v]_i\) is a bit. The \(hm\) columns of the \(U_i\) are genuine rows
written vertically under one independent secret \(s'\). The owner publishes
\(K,(B_i)_i\) and erases the generation secrets. This local key serves both
roots and outgoing certificates. To reach the all-uniform law we change
first the \(U_i\) while \(v\) is known, then \(K\), using independent shifts
across owners. Restoration follows the opposite order.

We allow \(b_* =8h^5\) summands and give the masks width \(W\), the least
power of two not below \(128h^6\).
For every bit and power the prover sends
\[
                  D_{i,p}=P_K(r_{i,p},2^p b_i),\quad r_{i,p}\in\{0,1\}^L
\]
using independent uniform seeds. For each equation \(a\) and power \(p\), publicly
compute a column \(Z_{a,p}\) by summing \(D_{i,j}\) over all set bits \(j\) of
\(2^p(A_0)_{a,i}\bmod q\), over all \(i\), and subtracting \(2^p(c_0)_a\) in the
bottom coordinate. There are at most \(b_*\) summands. For an honest assignment
this is \(P_K(R_{a,p},0)\) with \(R\) the corresponding integer sum of seeds.

Each of the \(m\) repetitions contains two kinds of masks. Their seeds
are independently uniform in \([0,W-1]^L\).

\begin{itemize}
\item Each bit has a fresh fair ordering of 0 and 1 and two lists of columns
\(P_K(u_p,2^p a)\), one per ordered value \(a\), with independent seeds at
every power.
\item Each equation and power has one mask \(P_K(u,0)\).
\end{itemize}

A zero challenge opens both lists, their order and all zero masks. On a
one, the prover identifies the position of each bit's value and opens
\(D_{i,p}\) minus that position's mask to zero at every power. It also
opens each \(Z_{a,p}\) minus its mask to zero. The verifier checks the exact
equations, binary order, box ranges on zero and integer seed range
\([1-W,b_*]\) on one. Unused responses have canonical padding. Responses
to one use ordinary seed subtraction. One order applies to all powers of
a bit in a repetition. The verifier derives the challenge from the received
masks and trusts no equation matrix supplied by the sender.

\subsection{Public challenge and exact implication}\label{sec:6.2}

The public calculation depends on the layered program itself, not just
its Boolean function. Each repetition scans bit masks in order $(i,l,p)$
(bit, list position $l=0,1$, power), then equation masks in order $(a,p)$.
The failure flag starts at zero. Two order flags reset to one for each
bit. For a column $(x,y)$ the residue starts at $y$. The program reads
$[v]$ once in coordinate order, low bit first. At bit $u$ of coordinate
$k$ only the one branch subtracts $2^u x_k$ modulo $q$. After the last
read, order flag $o$ survives only if the residue is within circular
distance $LWt$ of $2^p(l\mathbin{\oplus}o)$. After both lists the program
sets failure if neither order survives and discards both order flags.
An equation mask sets failure if its residue is farther than $LWt$ from
zero. Failure is permanent.

Each transition to the next read includes the intervening updates and
initializations. A state records layer, residue, failure and both order
flags (zero when unused). Even after failure the program makes exactly
$h$ reads per column and no other reads. The last update leads directly
to terminal $p_j$ equal to the failure flag. Thus malformed mask values
cannot alter the public schedule. Each repetition has at most $24h^5$
columns and each read layer at most $8q$ states.

Public evaluation proceeds backwards, layer by layer, without simplifying
the program. The terminals are \(p_j G'_{:,j}\) in repetition \(j\) with
prediction bit \(p_j\). A read of bit \(i\) with children \(z_0,z_1\) evaluates to
\[
                     z_0+B_i[z_1-z_0],
\]
where brackets denote the binary right inverse of \(G'\). Summing the \(m\)
starting values gives \(Z\); the \(m\) bits \([Z+(q/2)e_{n+1}]\) are the challenges.
Both bracket operations concatenate the low-first $w$ bits of each least
nonnegative residue in coordinate order. Bit $j$ challenges repetition
$j$, numbered from one; the challenge is recomputed, not transmitted.
Against \((-s',1)\) a read follows the selected child with error at most \(mt\).
If the challenge vector equaled the predictions, the projected discrepancy would
have magnitude \(q/2\), impossible since \(24h^6m^2t<q/2\).

An accepting zero forces prediction zero. Thus some repetition has prediction zero
and accepting one. For that repetition each global list is within \(2LWt\) in
projection of the power encoding of a \emph{single bit}, and each equation column
is within \(2LWt\) of zero. Decode using the highest power. The error of each
power of an equation on those decoded bits has magnitude at most
\(2(b_*+1)LWt<q/4\). For a nonzero residue of 2-adic valuation \(a\),
multiplication by \(2^{w-1-a}\) gives \(q/2\), so every equation holds exactly.
The inequalities follow from \(m\le2h,L\le48h,W<256h^6,t\le h^2/128^2,q\ge
h^{16}\). This proves simultaneous soundness for arbitrary accepted bytes. On
honest columns the decoded bits are the actual ones. Extraction here is a
computation using the locally generated secret in a comparison, never an oracle
postulate.

\subsection{Statistical change of bits at a uniform local key}\label{sec:6.3}

The openings reveal differences involving sums of seeds. A column that
looks uniform on its own may cease to do so given these differences.
For adaptive use we need one fixed-key bound uniform over the rows and
both satisfying assignments, with expectation at most \(\epsilon\) per block.

Fix a proposed \emph{whole} challenge pattern. Zeros reveal the sampled
order and seeds. On ones the displayed position is fair. Each displayed
seed vector has form \(R-u\) for a single seed or a sum specified by public
row bits. The unused position has independent wide seeds and the opposite
bit. Replacing its columns by uniform costs at most \(2^{(m-L)/2}/2\) each
in expectation over keys by~\eqref{eq:4}. The displayed data and global
columns determine all other masks, including the equation masks by
subtraction from \(Z_{a,p}\). Before reconstruction the indices and seed
differences jointly have a law independent of the assignment.

We replace global columns individually. In estimating one replacement we
reveal \emph{all other global seeds} and fix the assignment on this side.
Subtracting known terms reduces every displayed difference involving the
remaining seed to that seed minus an independent box vector. Its coefficient
never exceeds one: each set bit of a public word is used once. There are
at most \(m(1+J_0 w)\) such appearances. In one coordinate the translated
boxes overlap on \([2-W,0]\), with conditional probability at least
\[
                  (1-1/W)^{m(1+J_0w)}\ge 1-m(1+J_0w)/W\ge3/4 .
\]
This probability is conditional on the other seeds and pattern, before
seeing the differences. Both shifts have equal likelihood on the overlap,
so the seed bit there remains fair. Coordinates factor. For the estimate we
also reveal seed bits outside the overlap. Given the good set of size
\(g\) and all displayed data, the column uses a uniform binary string on those
\(g\) rows, up to translation. For a fixed matrix the distance decreases on adding
good coordinates, by convolution. Since the good indicators are independent, its
average is bounded above using independent probability \(3/4\), \emph{regardless
of the row coefficients}. This gives a single bound as a function of the matrix
even when the public equations are adaptive. By~\eqref{eq:4} and Jensen the
expectation of this last bound per column is at most
\[
                   \tfrac12\sqrt{2^m(5/8)^L}.
\]
Translations by revealed data or encoded bits preserve the bound.
After each replacement we forget the extra revelations. The triangle
inequality now gives a comparison to a common law of displayed data and
replacement columns. Reconstructing masks, recomputing the challenge and
retaining the mass of just the prescribed pattern is the same substochastic
map on both sides. Summing both endpoint errors over patterns gives a
fixed-key bound on total distance whose expectation is at most
\begin{equation}\label{eq:11}
  2^{m+1}\left(8mh^5\,2^{(m-L)/2}/2
               +8h^5\sqrt{2^m(5/8)^L}/2\right)\le\epsilon .
\end{equation}
For instance \((5/8)^L\le2^{-L/2}\) makes the individual square root at most
\(2^{-15m/2}\). The whole expression is at most \(16mh^5\cdot2^{-13m/2}\), which
is below \(2^{-3h}\) for \(m\ge h\ge256\). There is no conditioning on a rare
accepting pattern. The comparison is for classical issuance with arbitrary quantum
continuation. It requires neither statistical hiding of an opened seed nor a
coherent prover.

\subsection{Root and edge equations}\label{sec:6.4}

A selector bit \(b\) chooses the primary system at zero. Words expand in
binary unknowns, low bit first. A public right side \(c\) becomes \((1-b)c\)
in a primary row and \(bc\) in an exceptional row. The unused system admits
the all-zero witness. These linear rows force extraction of a valid
witness on the selected side.

\begin{itemize}
\item In a root block the primary rows express~\eqref{eq:3} in every slot with one
common string of residues per location. The seeds are binary. Write
\(\eta=u-t(1-b)\) with \(u\) having \(\lceil\log_2(2t+1)\rceil\) bits. This loose
interval alone could extend above \(2t\), so also impose \(u+u'=2t(1-b)\) with the
same width nonnegative slack. Thus even a malformed primary opening gives a
correct read in every genuine slot. Check record syntax and~\eqref{eq:8} at use,
separately. There is no equation on the sender's sharing randomness.
\item In an edge block the primary rows are \(F X=(1-b)P_e\) for the edge image
defined in Section~\ref{sec:7}. This is the linear map on binary inputs, with
image words read as residues.
\item In either block the exceptional rows express a path of Section~\ref{sec:5.2}
for the public verification key. The leaf uses its public digest times \(b\).
Each node equates the linear image of its fields to the binary expansion
of the next image. The last right side is \(b\) times the local public
value. Type constants are multiplied by \(b\). To route a child bit \(x\) to the
right when direction \(d=1\), impose \(x=x_L+x_R,\ x_R+s=d,\ x_L+s'=b-d\) with
binary slacks. The sibling follows the exchanged directions. The disjoint
parts sum to the two inputs, with one direction for all bits of the node.
At \(b=1\) these are the ordered fields, and the unused exceptional system has the
all-zero solution at \(b=0\). Residue encodings are unique since \(q=2^w\).
\end{itemize}

The depth includes at most \(h\) internal levels. Each internal level uses at most
\(s_H+12H+2\) bits and as many equations including routing, by substituting the
disjoint sums directly into the image rows. The leaf needs at most \(s_H+H\),
including its own salt in addition to the \(d_T\) internal salts.
Together these use less than \(h^4\) of either budget for \(h\ge256\). One
location uses at most \(8(2h+1)w(L+2w+n+2)+(2h+1)w\) of either, less than \(2h^4\)
since \(L\le48h, w\le h/2\) and \(h\ge256\). Group locations greedily in public
order with at most \(4h^4-1\) primary bits and as many primary equations per
block. The path, edge preimage system and selector fit the remaining budgets.
Each block independently repeats the path witness for the \emph{same}
verification key. We check every block, but one exceptional block suffices
to classify an unissued root. We assume no agreement between branch choices.

\paragraph{Row and transcript order.}
The greedy limits determine maximal consecutive groups. Bits start with
the selector, followed by primary data and the path from leaf to root.
A root location begins with the payload, then $(r,u,u')$ by slot,
payload coordinate and power. Each triple gives projection equations
top to bottom, then the slack equation. An edge uses $X_e$ in input order.
An internal node starts with direction, sibling, then routing variables
$(x_L,x_R,s,s')$ per bit, child before sibling, with the three equations
in displayed order. Each node then gives its salt and, except at the root,
output bits. Image rows follow shift and coordinate order. Unknown terms
move to the left and constants to the right without row operations.
These indices govern all columns and sums.

Each block sends $D_{i,p}$, then each repetition's masks in scan order
followed by its response. Zero gives the first value of each ordered pair,
then the seeds in scan order. One gives all selected position bits, then
differences by $(i,p)$ and $(a,p)$, respectively. Integer ranges follow
Section~\ref{sec:6.1}. The shorter response is zero-extended on the right
to the longer length. Any other length, out-of-range field or noncanonical
fill causes rejection before the equation checks.

\section{Scheme and correctness}\label{sec:7}

Only the integers and deterministic layouts are common parameters. There
is no sampled global string or setup authority. Owner \(i\) independently
generates the keys of Sections~\ref{sec:5} and~\ref{sec:6} under its own
name. For each outgoing edge it publishes \(P_e=F
X_e\) for independent fair \(s_H\)-bit \(X_e\) and keeps that preimage in the
edge key. For each party it owns, it generates a separate genuine
projection key per physical slot at every location of Section~\ref{sec:4.2}:
one terminal location per origin and one copy of each other location.
All projection keys are public. At each location the owner retains an
independent uniform physical selector and only the selected slot secret.
It erases all other generation data. Corruption therefore reveals neither
evaluation secrets nor unselected projection secrets. Issuance binds each
object to the fixed directory: roots use verification data of the
\emph{origin}, steps those of the \emph{tail}.

\paragraph{Encrypt.}
The sender generates the tables and opening blocks of Section~\ref{sec:4}.
Every slot at a location encrypts the same payload by~\eqref{eq:3},
including the edge opening vector when applicable. A fresh key from
Section~\ref{sec:5.1} uses the origin's hash. Its verification key, the
origin, header, candidate arrays, opening blocks and delivery columns
form the root body. The sender appends the checks of Section~\ref{sec:6}
with primary data and signs the canonical encodings of the entire body
and checks. Verification parses, checks every block and verifies the
signature. Selected reads are deterministic, with syntax and opening
tests on the records actually used.

\paragraph{Extend.}
After validation as in Section~\ref{sec:2}, a return merely truncates the
path. For a new endpoint the proxy reads the payload with the edge key,
checks syntax and~\eqref{eq:8}, and appends the payload with a certificate.
An ordinary certificate contains a fresh key from Section~\ref{sec:5.1}
at the tail, the edge check of Section~\ref{sec:6} using \(X_e\), and a
signature covering the exact message \((R,e,O_e)\), verification key and
full check. Validation covers all three. The local check needs only the
edge image and public verification key; the signature binds the message.
As in~\cite[Section~5.3]{v100}, with probability \(2^{-4h}\) the proxy tries
a uniform certificate string and substitutes it if it verifies for the
same message. Thus every verifying certificate for that payload has
positive support.

\paragraph{Decrypt.}
After validation the recipient reads its vertex share with the retained
projections and checks syntax. The path records and vertex share, without
opening secrets, determine the reconstruction of Section~\ref{sec:4}.
Any failed check gives failure. Even malformed but syntactically legal
equations have the specified total deterministic evaluation.

\paragraph{Correctness.}
The invariant is that the current path carries original shares and ends
at an authorized vertex. It holds for the empty path. A return keeps a
valid prefix; a proper extension reads the original payload from the
unchanged root and certifies it. The direct checks accept honest data
for either challenge bit. All signatures and openings verify even on the additional
sampling branch, and the power margins give exact records. Each key
decodes to the same named vector on every route. Induction therefore
covers \emph{every finite length}, including arbitrarily many loops and
cycles on a fixed directory. The procedure is nonrecursive and accumulates
no noise. Correctness excludes no bad key, collision or unlikely tape.

\section{Changing the oracle implementation}\label{sec:8}

Later disclosure must agree with every earlier use of the selected secret.
We first change the other slots, leaving private reads intact. Fix a
message side and polynomial clock \(Q\ge1\). Each owner has separate root
and step key pools as in Section~\ref{sec:5.2}, indexed by call ordinal;
unused entries remain unsigned. Here \(Q\le2^{d_T}\), with the expanded
clock of Section~\ref{sec:11} for coherent batches.

\subsection{Preparation and simultaneous changes}\label{sec:8.1}

On oracle calls we omit the uniform certificate trial at cost at most
\(Q2^{-4h}\), without altering the game's \emph{original} support. Tree
replacements and possible stops cost what Section~\ref{sec:5.2} specifies.
On every publicly valid path with an exact issued root we now insist on
the original payload at each released edge, even on a nonderivative.
Uniqueness justifies this change at cost at most \(\epsilon\) per potential
honest challenge opening block by Section~\ref{sec:4.3}. The timing matters:
we impose this rule \emph{before} any block changes and retain it even
when another opening later verifies. Hidden steps are as yet unaffected.
The following preallocation does not change the law.

Each directory location has one independent uniform XOR translation \(\pi\)
on variable label coordinates for the whole run. The initial tuple has
all variable coordinates zero, so the selected physical slot is uniform.
Each root has independent vectors by name and label, shared only within
that root, two for each variable name and one for a fixed label. The
initial tuple carries the original packet. Per dealing and location a
fresh independent uniform XOR translation \(\rho\) maps physical positions
to candidate indices. The initial index \(\rho(\pi(\mathrm{initial}))\) has
the law of Section~\ref{sec:4.3}. Both maps need only fixed numbers of fair
bits. Other tuples use their own candidates' coefficients in~\eqref{eq:6}
with the corresponding vectors and fresh errors. These responses stay
private. Selected records are unchanged; the header uses only forced base
labels and its own wires.

Four decision comparisons suffice to give the alternatives valid openings
and deliveries. Throughout, the oracles have the \emph{selected secrets}
and original records. None of these comparisons uses extraction.

\begin{enumerate}
\item We change all local \(U_i\) matrices and every \emph{unselected}
delivery key to uniform together, adding the known gadget shifts to the
former. Even at a uniform matrix a fresh sender knows the seeds for a
primary opening. No private algorithm needs an unselected secret.
\item We change all local check keys \(K\) to uniform while the \(B_i\) are
flat. Now~\eqref{eq:11} lets us switch every issued root block and
ordinary issued certificate to the exceptional data for its signing key,
on challenge and nonchallenge requests alike. Unused positions stay
unsigned. At uniform unselected delivery keys the \emph{challenge} columns
become independently flat by Section~\ref{sec:3.1}. The checks no longer
need delivery seeds, and each game signs its own bytes rather than reusing
a signature on modified data.
\item We restore the local check keys while \(B_i\) remains flat. The
\emph{same} reverse comparison turns the unused uniform opening blocks of
challenge edges into genuine~\eqref{eq:8} on the extra records, by
Section~\ref{sec:3.2} with known offsets \(Jx\). The test lacks the unused
opening secrets, but even an alternative submitted on a hidden edge can
be verified publicly. The original payload, membership, decryption and
proxy reads still follow the initial choice. Unselected deliveries remain flat.
\item All opening secrets can now be generated locally. We restore the
\(U_i\) and unselected projection keys together. First, at the uniform
endpoint the same fixed-key estimate replaces flat unselected columns
by~\eqref{eq:3} for \emph{their own alternatives}, including the associated
opening vectors. The reverse decision test uses~\eqref{eq:3} at both ends.
It needs no unselected projection secret and knows the local \(v\)'s for
the gadget shifts.
\end{enumerate}

Within each comparison all switched blocks move in the same direction.
Disjoint blocks and independent shifts give the joint law. At uniform keys
we sum the fixed-key distances conditional on the history before issuance
over potential calls and keys, then average. Later signatures, local
computations, classical continuations and coherent decryption are channels
on these data. No disclosed secret changes.

\subsection{A single control for both kinds of authenticity}\label{sec:8.2}

All verification data are now locally generated in sound mode, but all
issued checks are exceptional. This distinction lets the reference oracle
avoid private slot reads on primary roots. After the public checks and the
frozen released-edge rule, it distinguishes two cases.

\begin{itemize}
\item If \emph{all} root blocks decode to primary, the oracle reads the
extracted records. A primary solution forces the same read in every
genuine slot by Sections~\ref{sec:3} and~\ref{sec:6}, even on hostile bytes.
The vertex record feeds deterministic reconstruction. An extracted edge
record must still open its designated public block. With all syntax and
opening tests in force, this answer agrees exactly.
\item Otherwise the oracle rejects any root absent from the issued
challenge log. An exact issued root needs one record listing every
hidden step exactly. Any discrepancy causes rejection. On paths that
pass, decryption is denied. The proxy truncates or tests the prospective
ledger before reading the new designated payload. A successful extension
issues the ordinary exceptional certificate and updates the list.
\end{itemize}

The comparison has already stopped on duplicate prepared root keys within
an owner. Exact issued roots always decode to exceptional, so these same
bytes could never have passed as primary in the reference experiment.

\paragraph{Registration before issuance.}
This classification applies to the classical registration events of
Section~\ref{sec:11} too. In the real experiment an earlier ordinary handle is frozen;
a later fresh challenge can coincide with its root, and an old hidden
step need not be on the new list. The probability is at most \(2^{-8h}\)
per fixed earlier entry and fresh challenge, as quantified in
Section~\ref{sec:11.2}. In the reference experiment such bytes are exceptional and the
unissued-root rule rejects them before issuance. It does not consult the
future. A difference at registration is thus already an unissued
exceptional-root discrepancy, not an assumption of disjoint real tapes.
The expanded clock counts the potential pairs and issuance opportunities
in the reference-prefix comparison below. In the real game no frozen
handle is revoked, reclassified or silently logged.

One test controls both kinds of discrepancy. Transposing disjoint blocks
of decision tops gives all matrices \(M\) in Section~\ref{sec:5}, with
response vectors \(Y\), one per owner. The test generates all other keys
and coins locally. It classifies the first discrepancy in deterministic
order \emph{before} checking any secret guess.

\begin{itemize}
\item For an unissued exceptional root the test traces the path and
signature of the first exceptional block as in Section~\ref{sec:5}. An
exact signed root at that position would already have been issued.
\item For an issued root the first discrepant hidden step determines the
case. A primary edge assignment gives a binary preimage of \(P_e\), hence
a collision with \(X_e\) or a guess. An exceptional assignment leads back
to the path and signature. If this certificate was issued earlier on this
exact tuple, the test returns the old answer. This convention covers old
histories that processed a nonderivative. It cannot arise on a reference
prefix: that rule rejected the root before issuance, every later successful
extension was on a derivative, and the still-hidden step would be listed.
\end{itemize}

For a collision \(u\ne0\) with \(F u=0\), \(\|u\|_\infty\le D_s+d_s=:B_s\), use
the old answer if
\begin{equation}\label{eq:12}
  |Y^T T_j u|_q\le s_H B_s t\qquad(0\le j<r_H),
\end{equation}
and the reference answer otherwise. Exact guesses retain the old answer.
Elsewhere the implementations agree. The test keeps all actual issuance
logs, including extra old signatures on off-reference histories. A rejected
discrepant path was a nonderivative, so the old operation made no derivative
update. Even a verifying unlisted certificate on the original hidden
payload counts as a discrepancy on a reference prefix. The real game has
no extra exclusion for it. A classical proxy call can change the signature
log. Decryption computes controls and answers reversibly, XORs the chosen
encoding and uncomputes all work.

For genuine responses~\eqref{eq:12} always holds by cancellation in the defining
equations and the support bound. For independent uniform responses and a
\emph{fixed} collision the probability of passing is at most \(2^{-r_H}\). Indeed
Section~\ref{sec:5} gives independent uniform multiples of a divisor at most
\(B_s\) and \((2s_HB_s t+B_s)/q<1/2\). Only reference prefixes are used for this
calculation. They are independent of all responses. The one-time guess bound
is~\eqref{eq:9}. For an edge preimage, until its release the reference process
uses \(X_e\) only via its image, since certificates use exceptional paths. A
single guess therefore succeeds with probability at most \(2^{H-s_H}\) by counting
images. Stop that estimate at release. A hidden step in a discrepancy has an
unreleased edge. No string is tested against a second candidate after a failed
comparison.

Let \(A\) count potential signing keys and edge secrets. In one
reference call the expected \emph{basis address weight} of disagreements with the
uniform-response controlled implementation is at most
\[
                         2^{-8h}+A2^{-8h}.
\]
This weight is a basis marginal, not the result of a measurement in the
reduction. Two clean XOR calls agreeing off a projector \(\Pi\) differ in
trace distance on input \(\sigma\) by at most \(2\sqrt{\operatorname{Tr}(\Pi\sigma)}\),
by purifying the input and bounding the norm on the projected component.
For classical requests the same bound retains the histories, including
identical extra bookkeeping on matching branches. Halted schedules have
inactive padding. We telescope with reference prefixes and common
controlled suffixes. Contractivity and Jensen bound the distance of the
uniform-response test from the reference by
\begin{equation}\label{eq:13}
  2Q\sqrt{(1+A)2^{-8h}}.
\end{equation}
This is \emph{one} computational comparison, with no square root on decision
advantage.

In particular the registration discrepancy is included in~\eqref{eq:13}, not
an extra term in the theorem. For \(Q,A\le S\),
\(2Q\sqrt{(1+A)2^{-8h}}\le 2S(1+S)\epsilon\). This is the oracle
charge in the \(4096 S^6\epsilon\) budget of Section~\ref{sec:10}.

\section{Changing labels and embedding all remaining rows}\label{sec:9}

\subsection{Exact symmetry}\label{sec:9.1}

Section~\ref{sec:8} leaves no selector dependence in a private read on a
primary root. On a challenge root, list comparison rejects an unissued
hidden step without consulting a latent payload. Released parties are
already active. Even the first successful new extension is admitted on
the strength of the available path and~\eqref{eq:2}, before the new edge
payload is read. All alternatives now have verifying openings.

A party becomes active globally on its first release, corruption or
successful listed use at any origin. Simultaneous admissions follow a
fixed order. Each uses the current admitted prefix, so intermediate
reached sets lie inside the final set. Section~\ref{sec:4.2} assigns
\emph{all} names incident to the activated owner's records, outputs included,
even if activation precedes the first challenge.

Why can the choice wait until activation when earlier roots are public?
For any unassigned variable name, we swap its two vectors in every dealing
across \emph{all} origins and precompose \(\pi\) with that coordinate flip at
every incident location. Coefficients, errors, opening secrets and delivery
tapes are indexed by physical position and candidate index, with \(\rho\)
fixed. Every physical packet and public byte, including all~\eqref{eq:8}
blocks, stays unchanged. So do extracted answers, signatures, available
steps and previous channels. No incident selector has been used or
disclosed. This is a measure-preserving
involution of the independent tapes. At an activation, reindex the old zero to the
assigned bit using this involution if needed. The newly selected physical slot is
exactly the previous designated one under the change of variables. The flips
commute. The choice of flips depends only on the invariant prefix and the admitted
operation. Equivalently, within each fiber of fixed previous public bytes and
oracle outputs, the flips permute equally likely tapes and act trivially
on quantum registers. This preserves both prefix mass and accessible
state even for a measurement-chosen activation. Future fresh pairs have
the same law, so the argument iterates.

Only the terminal selector of a currently ineligible origin needs the
local choice of Section~\ref{sec:4.2}. We translate it independently after
the name flips. It is unused before activation, has no challenge array at
any time and is independent of shared locations. Primary reads use only
extracted data. Thus one translation per location couples all earlier
payloads, and the online choices preserve the view. No forbidden tuple is
ever selected, even at corruption after arbitrarily many challenges.

\subsection{Simultaneous affine embedding}\label{sec:9.2}

At the physical images of forbidden tuples alone apply the genuine-key replacement
of Section~\ref{sec:3.1} to every challenge delivery column. This costs at most
\(\epsilon\) per column. The positions are known from the translations at
initialization. No symmetry is invoked after this change.

All rows share one decision secret \(s\). In each root the vector at label
\(b\) is \(t_i+bs\), with fresh independent uniform \(t_i\) by name and label.
The public header carries the fixed marks of Section~\ref{sec:4.2} in this
representation. In~\eqref{eq:6} a marked input can serve as a pivot \(p\).
We sample all other coefficients and obtain the pivot from a fresh decision row:
\begin{equation}\label{eq:14}
  a_p=A_*-\sum_{i\ne p} b_i a_i-b_o g,\qquad
  y=b_*^{\mathrm{row}}+\sum_i a_i^T t_i+g^Tt_o+\Delta .
\end{equation}
Here \(b_*^{\mathrm{row}}\) is the sample response, \(\Delta\) is the bit offset
on message rows and zero otherwise, and output-key terms are absent on bit rows.
This order is possible because the tuple-to-index bijection precedes and
is independent of the coefficients. All-zero labels allow direct sampling.
We now have numeric records at every permitted tuple and numeric public
data, including clear starts and message rows. Local generation of all
permitted projection and opening keys lets us evaluate~\eqref{eq:8}
and~\eqref{eq:3} normally on those records.

At a forbidden tuple the inputs are known, so coefficients and errors can
still be sampled locally. What is missing is the value of the affine record
\[
                 x=x_0+D s,
\]
where the index row of \(D\) is zero and the response rows are \(g^T\). No numeric
value of this record is needed. For an edge use an independent shift \(u_z\) and
write \(z=u_z+s\) in its candidate block. In row \(j\) of~\eqref{eq:8}
use~\eqref{eq:5} with shift \(u_z\), offset \((Jx_0)_j\) and coefficient the
transpose of row \(j\) of \(JD\). This generates the actual public block including
its prefix. The payload is now \(o_0+D' s\), by stacking \(x_0,u_z\) and
\(D,I_n\), or just \(x_0,D\) at a vertex.

The forbidden delivery key has \(v=u_v+s\) with its own independent shift
shared across roots. Its public rows follow Section~\ref{sec:3.2}. Delivery
of component \(i\) at power \(p\) adds to \(P_K(r,0)\) a fresh row from~\eqref{eq:5}
with shift \(u_v\), offset \(2^p(o_0)_i\) and coefficient the transpose of \(2^p
D'_{i,:}\). Its fresh error gives exactly the modified genuine-key law.
No proof seed or bit expansion of an unknown is needed: exceptional checks
depend only on the public statement and path.

Conditional on \(s\), shifted secrets and named vectors are independently
uniform where required. Each pivot or top adjustment bijectively translates
a fresh uniform row given its past. Independent errors have the prescribed
law. This gives the genuine joint law, including the correlation of an
opening block with its delivery. Under uniform responses the right sides
of~\eqref{eq:14} are independently uniform given coefficients and past data.
\emph{Every} message row uses~\eqref{eq:14}. No other issuance, retained key,
path witness, check or oracle uses the chosen message. No forbidden key is
disclosed, and the reference rejects discrepancies without reading forbidden
payloads. Hence the two uniform interactions agree exactly, quantum channels
included.

\section{Single-execution loss and statistical absorption}\label{sec:10}

The two sides meet at the same uniform interaction. To account for the
return trip with the correct signs, let \(g(T)\) denote genuine minus
uniform acceptance probability. The rows below run from real to middle
on each side; the signs follow the traversal from side zero to side one.

\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Comparison & Side zero & Side one \\
\midrule
Local evaluation matrices and unselected projections to uniform & $+$ & $-$ \\
Local column keys to uniform & $+$ & $-$ \\
Restore column keys and insert alternative edge blocks & $-$ & $+$ \\
Restore evaluation matrices and unselected projections & $-$ & $+$ \\
Both oracle controls using the shifted matrices & $+$ & $-$ \\
Simultaneous affine rows, forbidden openings and deliveries & $+$ & $-$ \\
\bottomrule
\end{tabular}
\end{center}

Complementing the output reverses a sign. Each of the resulting twelve tests is
directly executable. In particular no conditional distribution from a distance
proof is a sampler required by a test.

A common row budget lets one input serve whichever test is selected.
For \(D_0=cP\), \(U=8D_0\), \(b_o=2h+1\),
\(L_o=L+(h+1)w\) and \(A=2NQ+N^2\), the following bounds suffice:
\[
\begin{aligned}
 S=100\big(&1+n+N+\ell+Q+h+A+N(s_H+r_H+hm+L)+2UL\\
           &+ Q[1+N^2 h+\ell+U(h+L_o+b_o w+1)]\big),\\
 T_0&=2^{12}S^6 .
\end{aligned}
\]
Each test fits in \(S\) rows with padding: at most \(8c(P-1+N)\le2U\)
directory delivery keys, \(N^2h+\ell\) header rows per challenge, and \(h\)
scalar, \(L_o\) opening and \(b_o w\) delivery rows per physical packet. The
first line includes verification matrices and hash tops. A column, block
or issuance change has at most \(S\) potential terms, or \(S^2\) when summing
over owners or origins before fixed-key averaging. Each call has at most
\(D_0\) root check blocks. Trees, circuit widths and strings are polynomial.

For \(Q\le2^{d_T}\) one traversal costs at most \(S\epsilon\) for certificate
sampling, \(S^2\epsilon\) for duplicate keys, \(S\epsilon\) for tree roots and
\(S\epsilon\) for opening uniqueness. The remaining costs are \(S^2\epsilon\)
for~\eqref{eq:11}, \(3S^2\epsilon\) for two uniform column changes and one
genuine column change, and \(2S(1+S)\epsilon\) for~\eqref{eq:13}. Thus
\begin{equation}\label{eq:15}
  \left|p_0-p_1-\sum_{i=1}^{12}g(T_i)\right|\le T_0\epsilon .
\end{equation}
In~\eqref{eq:15} the equality of the two uniform endpoints is exact. Only the
explicitly bounded statistical distances enter the remainder. In
particular~\eqref{eq:13} is applied to a statistical disagreement probability.

Indeed the total charge on the two traversals satisfies
\[
  2\bigl(3S+5S^2+2S(1+S)\bigr)\epsilon
  =(10S+14S^2)\epsilon\le4096 S^6\epsilon.
\]

At full depth \(T_0\epsilon\le1\) implies \(Q\le2^h\). A separate decision
test \(F_*\) on \(4T_0\) rows accepts unless some zero top has a response of
centered magnitude above \(t\). Genuine inputs always pass. A uniform row
violates this support condition with probability \(a=2^{-h}(1-(2t+1)/q)\ge
2^{-h-1}\ge\epsilon\). Thus
\[
    g(F_*)=1-(1-a)^{4T_0}\ge \frac{4T_0 a}{1+4T_0a},
    \qquad 2g(F_*)\ge \min(1,T_0\epsilon).
\]
When \(T_0\epsilon\le1\), four fair bits select among sixteen slots: the
twelve tests with one common orientation, two positive copies of \(F_*\)
and two constant-zero tests. For one orientation~\eqref{eq:15} gives~\eqref{eq:1}.
When \(T_0\epsilon>1\), \(F_*\) alone suffices by the trivial probability
bound. Inputs are padded to \(4T_0\) rows. At full depth this proves the
finite inequality. The slot choice is independent of the adversary and
its transcript; neither test estimates the sign in another execution.
For \(d_T=k^2\) the inequality holds if \(Q\le2^{k^2}\) or
\(T_0\epsilon>1\), hence eventually for \emph{every} polynomial clock.
Neither scheme algorithm checks a query bound.

To see exactly where the statistical remainder goes, write
\(G_{\mathrm{sum}}=\sum_{i=1}^{12} g(T_i)\) for the oriented sum. In the
mixture branch the two orientations satisfy
\[
  16g(R_\pm)=\pm G_{\mathrm{sum}}+2g(F_*),\qquad
  16\max_\pm |g(R_\pm)|=|G_{\mathrm{sum}}|+2g(F_*)\ge |p_0-p_1|.
\]
The two positive slots absorb the whole statistical remainder, not just
its asymptotic order. This completes the proof for the ordinary interfaces;
Section~\ref{sec:11} verifies that the same tests implement the batch interface.

\section{Registered-batch coherent re-encryption}\label{sec:11}
A classical proxy can record the step it actually issued. A coherent
caller need not choose a single step. We keep the ordinary classical
proxy and add a handle that charges every admitted possibility at
registration, without measuring the address at use.

\subsection{Registration and the frozen domain}\label{sec:11.1}
A classical request gives a batch number and a polynomial list of public
root--edge pairs $(R,e)$. Reusing a registered number fails without
changing the ledger or the handle. After removing duplicate pairs, the
proxy processes the list lexicographically by root bytes, tail and head.
Each pair has its \emph{own} snapshot, taken just before processing it.
The snapshot includes earlier admissions in the batch but no later ones.
It governs matching and admission now and the path test at every later
use. The proxy saves the decision and step or failure with the snapshot
and updates the live ledger on admission before considering the next pair.
For $e=(i,j)$ the rule depends on whether any record has root bytes $R$.

\paragraph{Issued root.}
A record $a$ \emph{matches} a proper-extension request precisely when its
root equals $R$ byte for byte \emph{and} the record admits such an extension:
some derivative for $a$ has a simple path to $i$ avoiding $j$. Equivalently,
$i$ is reachable from $r_a$ in $D\cup J_a$ after deleting $j$ (a deleted
start reaches nothing). Loops only truncate. The matching set $\mathcal M$
is computed separately by record, never from a union of the $J_a$.
Root equality alone does not authorize an update.

An empty $\mathcal M$ means denial, not a return to the ordinary-root rule.
Otherwise the proxy tests~\eqref{eq:2} prospectively with $e$ added to
every $J_a$ for $a\in\mathcal M$. An unsafe pair gets no step. On success
the proxy prepares one randomized step with the designated payload and
lists its exact bytes in every matching record, even if the extension
will have zero query amplitude. At use, the supplied path must itself
be a derivative in one admitted matching record under its frozen tests.
Different records cannot supply different parts of the path.

\paragraph{Ordinary root.}
With no record at these root bytes, ordinary transformation is available
on \emph{all} applicable inputs at the root. The proxy prepares one ordinary
randomized step or failure using the scheme's validation and edge checks.
There is no challenge list to update. For either kind of root, truncation
on a registered pair is public after validation. Only the handle is
returned. It fixes the admission rules, available-step tests and coins at
registration. Later challenges and disclosures cannot change the domain.
A fresh batch resamples coins.

\paragraph{Coherent use.}
For address $a$ and target $y$ the handle $H$ implements
\[
 |a,y\rangle\longmapsto |a,y\oplus f_H(a)\rangle,
\]
where $f_H$ encodes the re-encryption result or failure. The address,
path syntax, certificates and snapshot are checked reversibly. Unregistered
pairs fail. The caller may superpose handles, origins, edges, paths,
validity and endpoints, including all edges for each registered root.
Coins are fixed per pair, not drawn per basis component. No address is
logged and no extra bit reports issuance. With a released re-key and
supplied randomness the adversary can also evaluate the public algorithm
reversibly on unregistered roots.

\subsection{Exactly what is excluded}\label{sec:11.2}
In Theorem~\ref{thm:main}, ``relative to'' fixes a challenge $a$, its
issuance time and its root $R_a$. For every later handle and every
successful proper extension at $R_a$, a \emph{single} record $b$ in the
pair's frozen matching set with $R_b=R_a$ witnesses both facts: the entire
input path qualified in $b$ at the snapshot, and admission listed the
exact appended step in $b$. That record suffices to deny decryption of
the whole output. It need not be $a$. Reusing a handle never lists
the step retrospectively in other equal-root records, even if a release
has since made them eligible. Lists and releases only grow, so reuse
cannot undo exclusion. Truncation preserves a derivative's witness.
A non-colliding earlier handle has no pair at $R_a$.

For example, suppose two challenges have Alice's root. At registration
only the older record lists a hidden step to Bob, the only available
route to him. An admitted extension from Bob to Carol is listed there
alone. Even if the edge from Alice to Bob is later released, another
call on the same handle does not add the step to Carol to the newer
record. The older record still covers the entire path.

\paragraph{The pre-issuance exception.}
An ordinary registration can enable a hidden step from the empty path
before a fresh challenge happens to produce the same root. The handle
keeps that step, whereas the new record starts with an empty list. An
unreleased, unlisted step need not yield a derivative even if it carries
the original payload.

\pagebreak
For a valid one-edge extension with no other issuances or releases, the
first two rows have a record at registration. In the last two a record
appears only later.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
At registration & Edge & Frozen extension & Derivative at later use \\
\midrule
Already issued & Hidden & Enabled & Yes, exact step listed \\
Already issued & Released & Enabled & Yes, released rule \\
Not yet issued & Hidden & Enabled & No, if still unlisted \\
Not yet issued & Released & Enabled & Yes, released rule \\
\bottomrule
\end{tabular}
\end{center}
For each earlier registered root and later fresh challenge, equality has
probability at most $2^{-8h}$: conditional on the classical prefix before
fresh encryption, even the first eight independent uniform coefficient
vectors of the public vertex packet for vertex zero in $U_0$ contribute
$8nw=8h$ fresh bits. There are $h\ge256$ rows in that packet, also for
$N=1$. This is a per-pair bound, not a bound independent of the number
of registrations. The real game neither aborts on equality nor rewrites
old capabilities. Exclusion in this case is statistical in the reference
experiment, not exact on every real tape.

\subsection{Reduction for frozen handles}\label{sec:11.3}
It suffices to analyze a stronger classical interface that returns the
table and the tests for implementing its unitary. For an ordinary root it
validates at the empty path, then uses the edge secret internally to
obtain a prefix-independent step even if the tail differs from the origin.
This can reveal a step at an unreachable tail. It is still an ordinary
selected read on a valid root, covered by primary extraction and the
unissued-exceptional control of Section~\ref{sec:8.2}.

For issued roots the stronger interface returns the admitted steps and a
snapshot of available steps. At released edges with reachable tails the
real re-keys recover the designated payloads, which can also be included
in the snapshot. Those parties are already active. Exact list membership
suffices for hidden steps without opening another party. Splicing valid
steps with a verifying certificate on each released edge justifies the
reach test after deleting the head. No witness path need be revealed.
Each new listing has a reachable tail in its own record and passes~\eqref{eq:2},
so the union and activation arguments of Sections~\ref{sec:2} and~\ref{sec:9}
still apply.

In the reference experiment the bytes of a future exact challenge root
decode to exceptional. The classifier rejects them as unissued at
\emph{registration}; it never changes a handle at use. Thus the discrepancy
falls under the reference-prefix comparison of Section~\ref{sec:8.2}.
The expanded $Q$ counts registration, each pair, each signing opportunity,
each snapshot entry and each query. Distinct issuance ordinals preserve
the signature and list invariant. The charge in~\eqref{eq:13} already
enters $4096 S^6\epsilon$ in~\eqref{eq:15}, so no collision term remains
in~\eqref{eq:1}. All issuance is classical. Computing, XORing and
uncomputing on the fixed data, then hiding the extra outputs, gives the
same $K=16$ bound with zero final additive error. Section~\ref{sec:13.1}
explains why a classical log of the queried address would change the channel.

\section{Space and dependencies}\label{sec:12}

Here \(\widetilde O\) suppresses powers of logarithms of parameter sizes. Each
projection key costs \(Lm\) bits. There are \(c(P-1+N)\) directory locations with
at most eight slots each. Per owner the shifted hash uses \(h(s_H+r_H-1)\) bits,
the local verification key uses \(Lm+hm^2\), and each outgoing image costs \(H\).
Hence the directory is
\[
              \widetilde O(N^4 n^2+N n^3).
\]
There are \(D_0=\Theta(N^4)\) locations \emph{per root}, with at most eight
\(\widetilde O(n^2)\)-bit coefficient arrays, opening blocks and deliveries each.
The public header costs \(O((N^2 h+\ell)(2n+1)w+h)\) bits. A path uses at most
\(N-1\) payloads of \(\widetilde O(N^2 n)\) bits each. Signature and verification
key together cost \(\widetilde O(n^3)\) per signed object.

Let \(B\) count bits plus equations supplied to Section~\ref{sec:6}, \emph{before}
its expansion. A location has \(\widetilde O(n^2)\) such data. A path to an
exceptional key costs \(O((d_T+1)h^2)\). The greedy grouping has
\(O(1+D_0\widetilde O(n^2)/h^4)\) blocks because a nonfinal block fills at least
\(h^4-1\) of one budget. Even with repeated paths, total root input is
\(\widetilde O(N^4 n^2+(d_T+1)n^2)\). Each step adds \(O((d_T+1)h^2)\) input. One
block transmits \(O(Bwm(m+L\log W))\) bits for the global columns, masks and
openings. The branching program is recomputed, never transmitted. Therefore
\emph{full} ciphertext bits are
\[
          \widetilde O\big(N^4 n^4+N(d_T+1)n^4+n\ell\big).
\]
The \(N\) term includes the root at \(N=1\), giving both bounds in
Section~\ref{sec:1}. Repeated algebraic checks dominate space. Evaluating
the residue-state prediction program can cost a much higher polynomial
in time; we claim no practical efficiency. Retaining one slot per location
and the edge preimage costs \(\widetilde O(N^2 n+n^2)\) bits per re-key,
or \(\widetilde O(N^3 n+N n^2)\) secret bits per user. No key or proof contains
the reduction's prepared signing tree.

For comparison, the level formula in v1.0.0~\cite[Section~5.4]{v100} has
\(\Theta(N^7 h)\) private scalar rows for growing \(N\), with separate projection
keys per scalar and origin, for \(\widetilde\Theta(N^8 n^3)\) such directory bits.
Its edge opening secrets alone extend \(\widetilde\Theta(N^7 n^2)\) private edge
bits by a factor \(\Theta(h)\) before delivery. Its primary relation uses at least
the binary delivery seeds, with a separate proof expansion costing order \(m^2\)
per copied bit before counting gates. Our bounds cover the entire encoding.
Neither layout gives a directory-independent cubic ciphertext or a lower
bound for arbitrary PRE.

\section{Limits of the construction}\label{sec:13}
Two costs survive truncation. A coherent proxy must preserve interference
between a return and a new edge, and the root still carries data for edges
that the walk may never visit. The following bounds are unconditional
under their stated hypotheses, not universal bounds on lattice PRE.

\subsection{Logging a superposed extension}\label{sec:13.1}

\begin{theorem}[Clean XOR and private logging]\label{thm:logging}
Let a deterministic classical function \(f\) be fixed for a call, including any
coins fixed before that call. Consider an implementation which on every basis
input \((a,y)\) returns the correct pure public output \(u_a=|a,y\oplus
f(a)\rangle\) and may update private state. It induces the clean XOR channel on
all inputs if and only if, in a purification with all discarded systems included,
the final private vector is identical on all basis inputs (up to a single common
phase). In particular any pair of addresses requiring distinct perfectly readable
ledger updates makes this impossible. For those two addresses the worst-case trace
distance from the clean oracle is at least \(1/2\). The constant is sharp on the
two-address domain.
\end{theorem}

\begin{proof}
The public output is fixed on basis inputs. What can change is the
coherence between them. In a purification of the fixed initial state and
implementation, let the address index denote the complete basis input,
suppressing the target label. Purity forces the final vector on each such
input to factor as \(u_a\otimes e_a\). On the equal superposition of
\(a,b\), the off-diagonal public entry in the \(u_a,u_b\) basis
is \(\langle e_b,e_a\rangle/2\) instead of \(1/2\). The difference matrix has
eigenvalues \(\pm|1-\langle e_b,e_a\rangle|/2\). Equality for every pair requires
inner product one, hence identical vectors, which also suffice by linearity. A
perfect log gives orthogonal vectors. Recording the single distinguishing bit and
discarding it realizes complete dephasing. On any pure input, even with a
reference system, the two parts on the two addresses have norms \(\sqrt
p,\sqrt{1-p}\). The trace distance is \(\sqrt{p(1-p)}\le1/2\). Convexity gives the
same upper bound for mixed states. This proves sharpness.

More generally a private binary test with average error \(e\le1/2\) for the two
equiprobable addresses forces distance at least
\[
                       (1-2\sqrt{e(1-e)})/2.
\]
Indeed project a purification onto the two test outcomes. Cauchy--Schwarz bounds
the private overlap by \(\sqrt{(1-e_0)e_1}+\sqrt{e_0(1-e_1)}\le2\sqrt{e(1-e)}\)
for conditional errors averaging to \(e\). The vectors with coordinates
\((\sqrt{1-e},\sqrt e)\) and \((\sqrt e,\sqrt{1-e})\) attain it.
\end{proof}

\paragraph{Application.}
At vertex 0, an empty challenge path with destinations 1 and 0 offers
an eligible proper extension and a truncation, respectively, when there
are no corruptions or releases. One log gains a hidden step; the other
stays empty. Storing the log in private quantum memory does not restore
public coherence. Registration avoids this premise by charging every
admitted potential extension before the call. Other notions of quantum
access with different future exclusion oracles remain open.

\subsection{Exact cost of the explicit mask layout}\label{sec:13.2}

This result concerns a specific design choice. Assume a root has \(D\) locations
each carrying at least \(h\) residues,~\eqref{eq:3} is used with one independent
length-\(L\) binary seed per power, and every seed bit is an explicit witness
variable. Assume further that at least one \(m\)-bit column per variable is sent
independently in each of \(m\) repetitions, in the uncompressed fixed-width
layout. Then even ignoring the signatures, the \emph{mandatory field length} is at
least
\begin{equation}\label{eq:16}
  D h w L m^2 \text{ bits}.
\end{equation}
This is \(\widetilde\Omega(D n^4)\). The bound follows by multiplying the exact
field counts. In Section~\ref{sec:6} the bit masks alone in a block with \(V\)
variables use exactly \(2Vwm^2\) bits. The direct check therefore attains the
exponent, including at \(D=\Theta(N^4)\). With \(d_T=h\), even one exceptional
path has at least \(h(s_H-2H-2)\) salt variables from the internal nodes
alone, in addition to the leaf salt. The masks force
\(\widetilde\Omega(n^5)\) per such certificate. For \(d_T=k^2\), the degree in
\(n\) of this term drops by one. These lower bounds match the respective upper
bounds up to logarithms for growing \(N\) with \(N\ge2\), and for the root terms
also at \(N=1\).

\subsubsection{An entropy obstruction even with correlated masks}\label{sec:13.2.1}

Counting fields alone says little about compression. The next bound
allows correlated masks, arbitrary lossless transcript encodings and an
actual challenge that depends on the tape.

\begin{lemma}[Conditional entropy of panels]\label{lem:panel}
Let \(R,U_1,\ldots,U_m\) be finite random vectors in an abelian group, using
ordinary integer subtraction in the application. Write \(Z\) for common auxiliary
information. For a prescribed pattern \(c\in\{0,1\}^m\) define
\[
                   P_c=(U_j-c_jR)_{1\le j\le m}.
\]
If the conditional Shannon entropies in bits satisfy \(H(R\mid Z,P_c)\ge s_c\) for
\(c=0,e_1,\ldots,e_m\), then
\begin{equation}\label{eq:17}
  H(R,U_1,\ldots,U_m\mid Z)\ \ge\ s_0+\sum_{j=1}^m s_{e_j}.
\end{equation}
If a transcript \(T\) with \(Z\) determines the \emph{actual} pattern \(C\) and
\(P_C\), then
\begin{equation}\label{eq:18}
  H(T\mid Z)\ \ge\ s_0+\sum_{j=1}^m s_{e_j}-H(R\mid Z).
\end{equation}
In particular these are lower bounds on fixed-width encodings of the respective data.
\end{lemma}

\begin{proof}
Each prescribed panel omits one coordinate in the invertible system
\(Y_0=R-\sum_j U_j,\ Y_j=U_j\). The zero panel gives exactly \(Y_{-0}\).
The panel for \(e_i\) gives exactly \(Y_{-i}\) in reversible coordinates,
since \(U_i-R=-Y_0-\sum_{j\ne i}Y_j\). With those coordinates fixed,
\(R\) is a translate of the missing one. The chain rule and the decrease
of entropy under conditioning give
\[
 H(Y\mid Z) = \sum_{i=0}^m H(Y_i\mid Z,Y_{<i})
       \ge \sum_{i=0}^m H(Y_i\mid Z,Y_{-i}).
\]
This proves~\eqref{eq:17}. Given \(Z,T,R\), we recover each \(U_j\) by adding
back \(C_jR\). Subadditivity yields~\eqref{eq:18} without any independence
assumption on \(C\). Both bounds are sharp for independent uniform vectors
in one finite group, fixed \(Z\), a fixed pattern and a transcript consisting
only of its panel. Each hidden entropy equals the logarithm of the group
size and the transcript uses exactly \(m\) such symbols.
\end{proof}

\paragraph{Consequence for the proof strategy.}
Fix a satisfying assignment in a block, and put its value, the public context and
the comparison key into \(Z\). Stack the \(d=V_0 w\) binary global seeds into
\(R\), so \(H(R\mid Z)\le Ld\). For \(U_j\) stack the mask seeds of the positions
representing the assigned bits at repetition \(j\). On a zero the order is given.
On a one the chosen position and differences are given. Hence the actual
transcript determines the panel, up to changing the signs of the displayed
differences. Extra equation openings can only give more information.

Suppose the fixed-pattern comparison makes the \(d\) global columns jointly flat
to distance at most \(\delta\), given \(Z,P_c\), averaged over these side data,
for the \(m+1\) indicated patterns. This is precisely the intermediate
\emph{before filtering by the actual challenge} in Section~\ref{sec:6.3}. The
global columns are determined by \(R,Z\). Couple them to a conditionally flat
\(md\)-bit string with disagreement probability at most \(\delta\), by matching
common mass for each side datum. Given the original columns, one disagreement bit
and at most \(md\) further bits on disagreements suffice to specify the flat
string. Thus
\[
                   s_c=(1-\delta)md-1
\]
works. For blocks with \(\delta\le1/4\),~\eqref{eq:18} gives
\[
           H(T\mid Z)\ge (m+1)(3md/4-1)-32md
                         \ge m^2d/2 \qquad(m\ge384,\ d\ge1).
\]
The uniform comparison key constrains any common fixed-width format that
works in that comparison. For a whole root with separate fixed-pattern
comparisons, the conditional bounds add when the blocks are independently
sampled given their common public context and fixed assignments. In the
actual independent layout the same cost is
already witnessed by~\eqref{eq:16}. More generally~\eqref{eq:18} applies per block
even when the repetitions within that block have arbitrary correlations. For a
block with \(D'\) locations, \(d\ge D' h w^2 L\), so cubic scaling in \(n\) is
impossible in this opening and joint-flatness method even after arbitrary lossless
compression of that block. The argument does not assume uniform actual challenges
or pay a guessing factor for them.

A scheme can fall outside the theorem by changing which linear information the
response reveals, reducing the number of represented seeds, or establishing a
different form of witness hiding. There is no unconditional claim of quartic cost
for all algebraic checks.

\paragraph{Depth tradeoff.}
For an injective allocation of one signature per leaf of a binary tree of depth
\(d\), the maximum capacity is exactly \(2^d\). Necessity follows by counting
direction strings, and a complete tree attains it. The scheme has no tree-capacity
check. The comparison uses a prepared tree only when the corresponding clock fits.
Polylogarithmic depth \(k^2\) suffices eventually for every polynomial clock. It
cannot justify every finite clock by that injection alone.

\subsection{Reversed prefixes, simultaneous pivots and the index}\label{sec:13.3}

\paragraph{Exact dependency depth.}
In a layout that always needs the preceding edge's input list, the path of \(N-1\)
distinct edges followed by its vertex needs a chain of \(N\) list reads. Each edge
table after the first follows its reversed prefix and in particular uses the
preceding party's list. The vertex table uses the last edge's list. The number of
graph-edge packet reads in the private tables is exactly \(s(s+1)/2\) on a simple
path of length \(s\). The tables occupy one level of storage. Repeated visits do
not increase this depth. This counts the specified evaluation algorithm only.

\paragraph{Why distinguish terminal locations.}
Fix an activated owner \(V_i\) in a directory with a second vertex \(j\) outside
the reached set. The forced base output one requires \(f_{V_i}\) marked one. At
target \(j\) this is consistent with the marked input wire for \(j\). At target
\(i\) the terminal input is the clear start, forced zero. It is impossible to
select the marked output there by the same no-forbidden-tuple rule. Origin \(i\)
is forever ineligible by Section~\ref{sec:2}. A separate terminal location permits
the proof to choose output zero locally at just that target. This example explains
the local exception in a system where all other selectors serve all origins.

In a row of~\eqref{eq:6} with labels \(b_i,b_o\), the coefficient of the unknown
decision secret is \(\sum_i b_i a_i+b_o g\). Holding other coefficients fixed, the
map from a marked pivot to this coefficient is a bijection. With all input labels
zero and output one its image is the singleton \(\{g\}\), of relative size
\(q^{-n}\). No choice of visible input coefficient can implement a uniform pivot
in that row. The public candidate list has independent arrays so it supplies a
different pivot for each permitted tuple. The remaining responses at forbidden
tuples are needed only through affine public blocks and deliveries.
Equation~\eqref{eq:5} moves their offsets to fresh tops. No scalar response there
is signed in the clear.

\paragraph{A limitation of sharing one coefficient array.}
Suppose one tries to retain identical coefficients while using \emph{independent} fresh
decision tops for two occurrences of the same pivot row with identical labels on
inputs and output. The two required tops then coincide deterministically, whereas
independent uniform tops coincide with probability \(q^{-n}\). More generally for
several tuples differing in their labels the vector of required tops is in the
affine image of their input incidence matrix tensored with the identity. If its
image size is \(B\) in a codomain of size \(M\), the distance to uniform is at
least \(1-B/M\), attained by uniform inputs and hence uniform image. For instance
with one marked input and output labels 0 and 1 the two tops differ by exactly
\(g\). Here \(B/M=q^{-n}\). This obstruction is about independent-pivot
simulation. It does not forbid a different distribution proof.

\subsection{No invisible selector from a check of the chosen slot
alone}\label{sec:13.4}

Consider a two-slot reader with retained fair bit \(I\). Fix an accepted address
with two distinct possible outputs \(a_0,a_1\) according to the two slots. A
selector-independent simulator which must also give a mutually consistent later
disclosure with the \emph{same independently fixed} \(I\) can match that read with
probability at most \(1/2\). Indeed at fixed public data its probabilities of
outputting \(a_0,a_1\) sum to at most one. More generally with conditional
probabilities \(p_j\) of the distinct answers the optimal probability is \(\max_j
p_j\). This is attained by a most likely answer. In particular independently valid
encryptions with no check between them do not establish the hypothesis for
changing selectors after an arbitrary primary read. Section~\ref{sec:6} forces
simultaneous agreement on primary reads. Exact challenge roots are dealt with
separately.

For any attempted deferred opening to \(T\) independent uniform bits, a
deterministic decoder with \(s\) bits of delayed state has at most \(2^s\) outputs
for fixed arrays, so success is at most \(\min(1,2^{s-T})\). A decoder enumerating
distinct vectors up to this limit attains it. With XOR reads of \(s\) binary
pairs, the exact count is \(2^{\operatorname{rank}M}\) for the binary matrix of
pair differences, since the image is an affine translate. The label choices in
Section~\ref{sec:9} are coupled to previously generated vectors, outside the
independent-target hypothesis.

\subsection{Scope of setup and provenance}\label{sec:13.5}

Every vertex and edge needs a public delivery key before encryption.
Honest owners independently generate evaluation matrices and exceptional
values as local verification parameters. We neither support malicious
directories nor rule out directory-free PRE. The checks are local
noninteractive algebraic arguments. Removing \emph{all} argument-like data,
even within individual keys and ciphertexts, would be a stronger reading
of ``0-NIZK'' and remains open.

The path semantics, affine sharing, selector symmetry, exceptional signing
tree, prediction method and final absorption build on the archived
preprint~\cite[Sections~2--10]{v100}. The changed distributions and their
comparisons are given here explicitly. In particular the specialized
checks incur the costs of this construction; they are not assumptions
about other schemes.

\pagebreak
\section*{Reproducibility and the remaining size question}
The companion \texttt{verify.py} needs only the Python standard library:
\begin{center}
\texttt{python3 -I -B -W error verify.py}
\end{center}
The 24 deterministic finite suites check graph and packet reconstruction,
selector consistency, projections, authentication, linear checks,
registration, entropy inequalities and the loss calculation. In particular
the registration test distinguishes both issuance orders, hidden and
released edges, unequal roots, repeated records and frozen snapshots.
It tests prospective denials and batch reuse. Synthetic probabilities
check both orientations of the signed sum and the clock cases; these
tests do not estimate a rare probability by simulation. No files or network
services are required beyond the program and the interpreter. These finite
checks do not certify the security theorem, an asymptotic lower bound or
the behavior of every quantum strategy.

On the return to Bob, Carol disappears from the path but the root still
carries her share. Whether a directory-independent cubic ciphertext can
support the same walks and registered access remains open.

\section*{Author contributions and disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}